\documentclass[11pt]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[letterpaper,textwidth=6.15in,textheight=8.72in,centering]{geometry}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={The Liouville function on practical numbers, and practical shifted primes},
  pdfauthor={Wren Aquila},pdfsubject={Practical numbers, Liouville function, shifted primes}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\newtheorem{conjecture}[lemma]{Conjecture}
\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\numberwithin{equation}{section}
\newcommand{\B}{\mathcal B}
\newcommand{\Bs}{\mathcal B^{*}}
\newcommand{\eu}{\mathrm e}
\newcommand{\Sing}{\mathfrak S}
\newcommand{\sH}{\mathsf H}
\newcommand{\cE}{\mathcal E}
\newcommand{\cP}{\mathcal P}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\ind}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}
\DeclareMathOperator{\li}{li}
\DeclareMathOperator{\rad}{rad}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\title{The Liouville function on practical numbers,\\and practical shifted primes}
\author{Wren Aquila}
\date{15 December 2026}

\begin{document}
\maketitle
\vspace{-1em}
\begin{abstract}
Let \(\B\) be the set of practical numbers and \(\lambda\) the Liouville
function. We prove that
\[
 \sum_{n\le x,\ n\in\B}\lambda(n)
 =x\Re\bigl[c_1(\log \eu x)^{\rho_1}\bigr]+O\!\left(\frac{x}{(\log \eu x)^2}\right)
\]
for a complex constant \(c_1\), where
\(\rho_1=-1.99646\ldots+6.25979\ldots i\) is a zero of an explicit entire
function defined by Dickman's function. The zeros of this function in the
half-plane \(\Re s\ge-5/2\) are located by a computation in interval
arithmetic, which is supplied as an ancillary file. Hence the practical
numbers up to \(x\) with an even and with an odd number of prime factors
differ in number by \(O(x/(\log x)^{1.99646})\). We do not prove that
\(c_1\ne0\). The proof applies the method of Tenenbaum and Weingartner at
the parameter \(z=-1\). In a second part we consider the primes \(p\le x\)
for which \(p-h\) is practical, where \(h\) is a fixed odd integer. We show
that the natural prediction for their number is governed by a constant
\(C_h\), a convergent series in constants of Weingartner. We conjecture that
the number of these primes is asymptotic to \(C_hx/(\log x)^2\), prove that
its upper limit on this scale is at most \(4C_h\), and at most \(2C_h\)
under the Elliott--Halberstam conjecture, and compare the conjecture with
counts up to \(10^{10}\).
\end{abstract}
\begin{center}\small
\end{center}

\section{Introduction and results}\label{sec:intro}

\subsection{The parity of the number of prime factors}
A positive integer \(n\) is \emph{practical} if every integer from \(1\)
to \(n\) is a sum of distinct positive divisors of \(n\). Write \(\B\) for
the set of practical numbers, which contains \(1\), and \(B(x)\) for the
number of them up to \(x\). Let \(\sigma(n)\) be the sum of the positive
divisors of \(n\) and put
\[
 \theta(n)=\sigma(n)+1 .
\]
By the criterion of Stewart and Sierpi\'nski \cite{Stewart,Sierpinski}, an
integer \(n=p_1^{a_1}\cdots p_k^{a_k}\) with primes \(p_1<\cdots<p_k\) is
practical precisely when
\begin{equation}\label{eq:criterion}
 p_j\le\theta\bigl(p_1^{a_1}\cdots p_{j-1}^{a_{j-1}}\bigr)
 \qquad(1\le j\le k).
\end{equation}
The empty product is \(1\). Saias \cite{Saias} showed that \(B(x)\) has
order \(x/\log x\), and Weingartner \cite{W15,W20} proved Margenstern's
conjecture that
\begin{equation}\label{eq:count}
 B(x)\sim\frac{c_0x}{\log x},\qquad c_0=1.33607\ldots
\end{equation}
(see \cite[\S1]{W15} and \cite[\S1]{PW}).

Let \(\Omega(n)\) be the number of prime factors of \(n\) counted with
multiplicity. On the practical numbers \(\Omega(n)\) has average and normal
order \(C\log\log n\) with \(C=1/(1-\eu^{-\gamma})\), by a theorem of
Weingartner \cite[Corollary 2]{W22}. His estimate for the average of the
number of distinct prime factors over the practical numbers up to \(x\)
\cite[Corollary 1]{W22} disproved a conjecture of Margenstern
\cite[Conjecture 5]{Margenstern} on the sum of this function over the
practical numbers (see \cite[\S1]{W22}).
Tenenbaum and Weingartner \cite{TW} then proved an Erd\H{o}s--Kac theorem
for practical numbers. Their proof rests on an asymptotic formula for the
sum of \(z^{\Omega(n)}\) over the practical numbers up to \(x\), where
\(|z|=1\) and \(z\) is close to \(1\) \cite[Theorem 10.1]{TW}. The present
paper treats the point \(z=-1\) of the unit circle, which lies outside that
range. Let \(\lambda(n)=(-1)^{\Omega(n)}\) be the Liouville function and
\[
 L_{\B}(x)=\sum_{n\in\B,\ n\le x}\lambda(n).
\]
Thus \(L_\B(x)\) is the number of practical \(n\le x\) with \(\Omega(n)\)
even minus the number of those with \(\Omega(n)\) odd.

Let \(\rho\) be Dickman's function, the continuous function on
\([0,\infty)\) with \(\rho(u)=1\) for \(0\le u\le1\) and
\(u\rho'(u)=-\rho(u-1)\) for \(u>1\). Define
\begin{equation}\label{eq:F}
 F(s)=1-\int_0^\infty\rho(u)\,(u+2)^{-s-1}\,\frac{\dd u}{u+1}.
\end{equation}
Since \(\rho(u)\le1/\Gamma(u+1)\) (Lemma~\ref{lem:dickman}), this is an
entire function of \(s\).

\begin{proposition}\label{prop:zeros}
In the closed half-plane \(\Re s\ge-5/2\) the function \(F\) has exactly
three zeros, all of them simple, namely \(s=-1\), \(s=\rho_1\) and
\(s=\overline{\rho_1}\), where
\[
 \rho_1=-1.99646752084009200233\ldots+6.25979879844795548712\ldots\,i .
\]
\end{proposition}

The proof of Proposition~\ref{prop:zeros} is computer-assisted. Analytic
bounds reduce the statement to finitely many inequalities for values of
\(F\) and \(F'\), and these are verified in interval arithmetic by the
ancillary program \texttt{certify\_zeros.py}. The bounds, the program and
its output are described in Appendix~\ref{sec:certificate}.

\begin{theorem}\label{thm:liouville}
There is a complex number \(c_1\) such that for all \(x\ge1\)
\[
 L_\B(x)=x\Re\bigl[c_1(\log \eu x)^{\rho_1}\bigr]
 +O\!\left(\frac{x}{(\log \eu x)^2}\right).
\]
\end{theorem}

\begin{corollary}\label{cor:parity}
We have \(L_\B(x)\ll x(\log \eu x)^{-1.99646}\) for \(x\ge1\). Consequently,
for \(x\ge2\), the number of practical \(n\le x\) with \(\Omega(n)\) even
and the number of those with \(\Omega(n)\) odd differ by
\(O\bigl(B(x)(\log x)^{-0.99646}\bigr)\).
\end{corollary}

We do not know whether \(c_1\ne0\). The proof gives
\(c_1=2\widehat E(\rho_1)/F'(\rho_1)\), where \(\widehat E\) is the Laplace
transform of the remainder function \(E\) of the integral equation
\eqref{eq:volterra}, and the method does not compute \(E\). A least-squares
fit of the shape of Theorem~\ref{thm:liouville} to the values of \(L_\B\)
at ten points \(10^7\le x\le10^{10}\) gives \(c_1\approx0.92+1.39\,i\)
(Section~\ref{sec:numerics}). Such a fit to finite data and the existence
statement of the theorem answer different questions about \(c_1\).

If \(c_1\ne0\), Theorem~\ref{thm:liouville} describes the oscillation of
\(L_\B\). Write \(\gamma_1=\Im\rho_1=6.2597\ldots\) and
\(w=\log\log(\eu x)\).

\begin{corollary}\label{cor:signs}
Suppose that \(c_1\ne0\), and write \(c_1=|c_1|\eu^{i\varphi}\). Then
\begin{enumerate}
\item[\textup{(i)}] for \(x\ge1\),
\[
 \frac{L_\B(x)}{x(\log \eu x)^{\Re\rho_1}}
 =|c_1|\cos(\gamma_1w+\varphi)+O\bigl(\eu^{-0.0035\,w}\bigr),
\]
\item[\textup{(ii)}] \(L_\B(x)\) takes positive values and negative values
for arbitrarily large \(x\),
\item[\textup{(iii)}] there are constants \(K\) and \(x_0\) such that, for
\(x\ge x_0\), if
\(|\gamma_1w+\varphi-(k+\tfrac12)\pi|\ge K\eu^{-0.0035\,w}\) for every
integer \(k\), then \(L_\B(x)\) is not zero and has the sign of
\(\cos(\gamma_1w+\varphi)\).
\end{enumerate}
\end{corollary}

Thus, if \(c_1\ne0\), the main term has the amplitude
\(|c_1|x(\log \eu x)^{\Re\rho_1}\). The ratio of this amplitude to the
error scale \(x(\log \eu x)^{-2}\) of Theorem~\ref{thm:liouville} is
\(|c_1|(\log \eu x)^{2+\Re\rho_1}\), with the exponent
\(2+\Re\rho_1=0.00353\ldots\) of \eqref{eq:margin}, and it tends to
infinity. The theorem bounds the remainder only from above. So for large
\(x\) the amplitude exceeds the remainder, by a factor which is at least a
positive constant times \((\log \eu x)^{2+\Re\rho_1}\). The main term
itself vanishes at the nodes of the
cosine, which occur at arbitrarily large \(x\). By (iii), all sign changes
of \(L_\B\) at large \(x\) take place in shrinking neighbourhoods of the
nodes \(w_k=((k+\tfrac12)\pi-\varphi)/\gamma_1\). Each of these
neighbourhoods contains a sign change, and a selection of one sign change
from each neighbourhood has successive values of \(\log x\) in ratio
tending to \(\exp(\pi/\gamma_1)\approx1.652\). The expansion does not
exclude several sign changes inside one neighbourhood, so we claim nothing
about consecutive sign changes. The proof gives no effective threshold,
and \((\log \eu x)^{2+\Re\rho_1}\) grows too slowly for this comparison to
say anything at accessible \(x\).

The proof of Theorem~\ref{thm:liouville} follows the method of Tenenbaum
and Weingartner \cite{TW}. Every positive integer factors uniquely as
\(m=nr\) with \(n\) practical and all prime factors of \(r\) greater than
\(\theta(n)\) \cite[Lemma 3.1]{TW}. This expresses the sum of
\(\lambda(m)\) over \(m\le x\) through \(L_\B\) and the sums
\(\Phi(X,y)\) of \(\lambda(r)\) over the integers \(r\le X\) free of prime
factors up to \(y\). For these sifted sums the relevant kernel is
\(\omega(u)=-\rho(u-1)/u\), with \(u=\log X/\log y\)
(Lemmas~\ref{lem:kernel} and~\ref{lem:sifted}). The corresponding sum of
the M\"obius function was studied by Alladi \cite{Alladi}, who showed that
it is asymptotic to \(X\rho'(u)/\log y\) for fixed \(u>1\) (see
\cite[\S1]{AA}). Alamoudi and Alladi \cite[Theorem 1.1]{AA} show that it
equals \(X\rho'(u)/\log y+y/\log y\) up to a remainder of modulus at most
\(CX/(\log y)^2\), uniformly for \(1.9\le y\le X\). For sums of
\(z^{\Omega(r)}\), the estimate \cite[Theorem 2.2]{TW} includes \(z=-1\),
with a kernel defined by a delay equation. At \(z=-1\) its remainder is
\(O\bigl(X(u^{-4}+(\log X)^3\eu^{-\sqrt{\log y}})/\log^2y\bigr)\). The
first term decays in \(u\), which our argument needs. The second term
does not, and it is at most of the order of the first when
\(y\ge\exp(49(\log\log3X)^2)\), the range for which we quote this
estimate at the end of Section~\ref{sec:sifted}. In an integral version
the explicit form of the kernel is Lemma 9.4
of Ford and Maynard \cite{FM}, who refer to \cite[Lemma 12.2]{Opera} for
the corresponding result on sums of the Liouville function over rough
integers. Section~\ref{sec:sifted} contains a self-contained proof of what
we use.

Inserting the sifted sums into the functional equation gives a Volterra
equation of convolution type for \(L_\B(x)/x\) on the scale
\(w=\log\log(\eu x)\), and the solution is governed by the zeros of \(F\).
For \(z\) near \(1\) the sum of \(z^{\Omega(m)}\) over \(m\le x\) has a
main term of order \(x(\log x)^{\Re z-1}\), which drives the equation. At
\(z=-1\) this sum is smaller than \(x/(\log x)^A\) for every \(A\), so the
equation has no driving term and its solution is driven by the remainder
alone. This is why the method yields the exponent \(\rho_1\) and does not
yield the value of \(c_1\). The zero \(s=-1\) of \(F\) would contribute a
term of order \(x/\log x\) to \(L_\B(x)\). Section~\ref{sec:beta1} shows
that its coefficient vanishes, by an argument which follows the pattern
of \cite[Lemma 7.5]{TW}. The remainder \(O(x/(\log \eu x)^2)\) in
Theorem~\ref{thm:liouville} depends on the bound
\(\sum_{n\in\B,\,n\le x}\sigma(n)/n\ll x/\log x\) of Pomerance and
Weingartner \cite[Corollary 5]{PW}, who used it to remove a factor
\(\log\log x\) from the remainder in the asymptotic formula for \(B(x)\)
\cite[Remark 1]{PW}. An exponent of \(\log x\) given by a zero of a
function of the same form as \(F\) also occurs in a theorem of Weingartner
\cite[Theorem 3 and Lemma 6]{Wmean}. The sum of the numbers of divisors of
the practical numbers up to \(x\) is asymptotic to a positive constant
times \(x(\log x)^{\delta}\), where \(\delta=0.7136\ldots\) is the zero in
the interval \((0,1)\) of a function \(1+\widehat h\), and \(\widehat h\)
is the meromorphic continuation of the Laplace transform of an explicit
function \(h\). Our function is \(F=1+\widehat M\), where \(\widehat M\)
is the Laplace transform of the kernel of the Volterra equation
(Section~\ref{sec:solution}). We have not found an earlier estimate that shows cancellation in the
sum of \(\lambda\) or of \(\mu\) over the practical numbers, or over the
integers with dense divisors considered in \cite{TW}, in a search for such
sums that covered the titles and abstracts of the arXiv, open repositories
of research output, the On-Line Encyclopedia of Integer Sequences,
question-and-answer sites for mathematics and the web at large.

\subsection{Practical shifted primes}
Every practical number greater than \(1\) is even. For a fixed odd integer
\(h\) put
\[
 S_h(x)=\#\{p\le x:\ p\text{ prime},\ p-h\in\B\}.
\]
Guo and Weingartner \cite[p.~2]{GW} expected \(S_1(x)\) to be asymptotic
to \(Cx/(\log x)^2\) for some positive constant \(C\). For general shifts
the heuristic that the events ``\(p\) is prime'' and ``\(p+a\) is
practical'' are roughly independent, so that the count should be about
\(x/(\log x)^2\), is stated in \cite{GWslides}. Pomerance and Weingartner
\cite[Theorem 1 and Corollary 1]{PW} proved the upper bound
\(S_h(x)\ll_hx/(\log x)^2\). They remark that it is likely to be best
possible apart from the dependence of the implied constant on \(h\), which
their proof shows to be \(\ll|h|/\varphi(|h|)\). The lower bound
\(S_h(x)\gg_hx/(\log x)^2\) is proved in the companion preprint
\cite[Theorem 1]{Aq}. Here we determine the constant predicted by the independence
heuristic and bound \(S_h(x)\) from above in terms of it.

Let \(C_2=\prod_{p>2}p(p-2)/(p-1)^2\) be the twin prime constant. For an
odd integer \(h\) and an even integer \(n\) put
\begin{equation}\label{eq:sing}
 \Sing_h(n)=
 \begin{cases}
 0 & \text{if }\gcd(n,h)>1,\\[2pt]
 2C_2\displaystyle\prod_{p>2,\ p\mid nh}\frac{p-1}{p-2}
   & \text{otherwise.}
 \end{cases}
\end{equation}
For every integer \(m\ge1\) the practical numbers divisible by \(m\) have a
relative density
\[
 r_m=\lim_{x\to\infty}\frac{\#\{n\in\B:\ n\le x,\ m\mid n\}}{B(x)}
\]
within the practical numbers, by a theorem of Weingartner
\cite[Corollary 3 and the display preceding it]{WSW}. Let \(\rad(h)\) be the product of the primes
dividing \(h\).

\begin{theorem}\label{thm:constant}
For every odd integer \(h\) the limit
\[
 C_h=\lim_{y\to\infty}\frac{\log y}{y}
 \sum_{b\in\B,\ 2\le b\le y}\Sing_h(b)
\]
exists and is positive. It equals the absolutely convergent series
\begin{equation}\label{eq:series}
 C_h=2C_2\,c_0\prod_{p\mid h}\frac{p-1}{p-2}
 \sum_{\substack{d\text{ odd, squarefree}\\ \gcd(d,h)=1}}
 \frac{1}{\varphi_2(d)}\sum_{e\mid\rad(h)}\mu(e)\,r_{de},
 \qquad\varphi_2(d)=\prod_{p\mid d}(p-2),
\end{equation}
in which the inner sum is the relative density of the practical numbers
divisible by \(d\) and coprime to \(h\). In particular
\(C_1=C_{-1}=2C_2c_0\sum_dr_d/\varphi_2(d)\), the sum being over the odd
squarefree \(d\), and \(C_h\) depends only on the set of primes dividing
\(h\).
\end{theorem}

\begin{conjecture}\label{conj:asymptotic}
For every fixed odd integer \(h\), as \(x\to\infty\),
\[
 S_h(x)\sim\frac{C_hx}{(\log x)^2}.
\]
\end{conjecture}

By Lemma~\ref{lem:Ph} the conjecture is equivalent to
\(S_h(x)\sim P_h(x)\), where
\begin{equation}\label{eq:Ph}
 P_h(x)=\sum_{\substack{n\in\B,\ n>1\\2\le n+h\le x}}
 \frac{\Sing_h(n)}{\log(n+h)}
\end{equation}
is the form in which the prediction is compared with data. This is the
expectation of Guo and Weingartner with its constant made explicit. At
\(x=10^{10}\) the ratio \(S_h(x)/P_h(x)\) lies between \(0.99985\) and
\(1.00008\) for the seven shifts \(h=\pm1,3,5,7,9,15\)
(Section~\ref{sec:numerics}).

For the upper bound we use the following hypothesis on primes in
arithmetic progressions. Let \(\pi(x,k,a)\) be the number of primes
\(p\le x\) with \(p\equiv a\pmod k\) and \(\li(x)=\int_2^x\dd t/\log t\).
For \(0<\vartheta\le1\) let \(\sH(\vartheta)\) be the following statement.
For every \(A>0\) there is \(\Delta=\Delta(A)\ge0\) such that, for
\(x\ge2\),
\begin{equation}\label{eq:H}
 \sum_{k\le x^{\vartheta}(\log x)^{-\Delta}}\ \max_{\gcd(a,k)=1}
 \Bigl|\pi(x,k,a)-\frac{\li(x)}{\varphi(k)}\Bigr|
 \ll_A\frac{x}{(\log x)^{A}} .
\end{equation}

\begin{theorem}\label{thm:upper}
Let \(h\) be a fixed odd integer and \(0<\vartheta\le1\). If
\(\sH(\vartheta)\) holds, then
\[
 \limsup_{x\to\infty}\frac{S_h(x)(\log x)^2}{x}\le\frac{2}{\vartheta}\,C_h .
\]
In particular this upper limit is at most \(4C_h\) unconditionally, and it
is at most \(2C_h\) if \(\sH(\vartheta)\) holds for every \(\vartheta<1\).
\end{theorem}

The hypothesis \(\sH(1/2)\) follows from the Bombieri--Vinogradov theorem
\cite[Theorem 18.9]{Kouk}. The Elliott--Halberstam conjecture, in the form
of \cite[Remark 18.10]{Kouk}, gives \(\sH(\vartheta)\) for every
\(\vartheta<1\), and the bound \(2C_h\) is the infimum of
\((2/\vartheta)C_h\) over these \(\vartheta\). The hypothesis \(\sH(1)\)
itself is false, by a theorem of Friedlander and Granville \cite{FG}
(Remark~\ref{rem:FG}), so the case \(\vartheta=1\) of
Theorem~\ref{thm:upper} has no content. In the proof the factor \(2\)
arises as the value of
\(\eu^{-\gamma}\bigl(2+\int_1^\infty(1-f_1(s))\dd s\bigr)\), where \(f_1\)
is the lower function of the sieve of dimension one. With the upper
function \(F_1\) of this sieve in place of \(f_1\) the same expression has
the value \(0\), and the conjectured value \(C_h\) is the midpoint of the
interval from \(0\cdot C_h\) to \(2C_h\) (Remark~\ref{rem:parity}). This
is a comparison of two integrals. It gives no lower bound for \(S_h(x)\)
and says nothing about other applications of the sieve.

The proof of Theorem~\ref{thm:upper} splits the primes \(p\) with \(p-h\)
not practical according to the practical part \(b\) of \(p-h\). Let
\(D=x^{\vartheta}(\log x)^{-\Delta}\) with a suitable constant \(\Delta\),
and let \(S_0\) be a large constant. The proof bounds the number of these
primes from below for each \(b\le D^{1/2}\), by the fundamental lemma for
\(b\le D^{1/S_0}\) and by the lower bound sieve of dimension one for
\(D^{1/S_0}<b\le D^{1/2}\). The latter bound has a positive main term only
if \(\log(D/b)>2\log(\theta(b)+1)\), which means roughly \(b<D^{1/3}\).
For the other \(b\) in this range it says no more than that the number is
nonnegative. The \(b>D^{1/2}\) are not sifted, and the mass of their
weights enters the bound. The sieve weights
\(w_h(b)\) attached to the practical numbers \(b\) have total mass exactly
\(1\) (Lemma~\ref{lem:mass}), which cancels the main term \(\pi(x)\), and
their distribution on the scale \(\log b/\log x\) is given by
Theorem~\ref{thm:constant}.

\subsection{Organisation and notation}
Section~\ref{sec:prelim} collects the facts on practical numbers, on
primes and on Dickman's function that we use.
Sections~\ref{sec:sifted} to~\ref{sec:beta1} prove
Theorem~\ref{thm:liouville} and its corollaries.
Section~\ref{sec:constant} proves Theorem~\ref{thm:constant},
Section~\ref{sec:upper} proves Theorem~\ref{thm:upper}, and
Section~\ref{sec:numerics} reports the computations.
Appendix~\ref{sec:certificate} proves Proposition~\ref{prop:zeros}.

Throughout, \(p\) and \(q\) denote primes, logarithms are natural and
\(\gamma\) is Euler's constant. We write \(P^-(n)\) and \(P^+(n)\) for the
least and the largest prime factor of \(n\), with \(P^-(1)=\infty\) and
\(P^+(1)=1\). Further \(\varphi\) is Euler's function, \(\mu\) the
M\"obius function, \(\tau(n)\) the number of divisors of \(n\) and
\(\nu(n)\) the number of distinct prime factors of \(n\). The letters
\(c\) and \(C\), without index, stand for positive absolute constants which
need not be the same at each occurrence. The constants implied by \(O\)
and \(\ll\) are absolute unless a dependence is indicated by a subscript.
In Sections~\ref{sec:constant} and~\ref{sec:upper} they may also depend on
\(h\), and in Section~\ref{sec:upper} on \(\vartheta\) and on the constants
in the hypothesis \(\sH(\vartheta)\).

\section{Preliminaries}\label{sec:prelim}

\subsection{The practical part of an integer}
The following factorisation is the starting point of both parts of the
paper. For general functions \(\theta\) it is \cite[Lemma 3.1]{TW}, and
for practical numbers it occurs in the proof of \cite[Lemma 6]{WSW}.

\begin{lemma}\label{lem:factor}
Every integer \(m\ge1\) has a unique factorisation \(m=nr\) with
\(n\in\B\) and \(P^-(r)>\theta(n)\). If \(r>1\), then \(r>2n\).
\end{lemma}
\begin{proof}
Write \(m=p_1^{a_1}\cdots p_k^{a_k}\) with \(p_1<\cdots<p_k\). Let \(j\) be
the largest index such that
\(p_i\le\theta(p_1^{a_1}\cdots p_{i-1}^{a_{i-1}})\) for all \(i\le j\), and
put \(n=\prod_{i\le j}p_i^{a_i}\). Then \(n\in\B\) by
\eqref{eq:criterion}, and if \(j<k\) then \(P^-(m/n)=p_{j+1}>\theta(n)\).
Conversely, let \(m=nr\) with \(n\in\B\) and
\(P^-(r)>\theta(n)\). Since \(\theta(n)>n\ge P^+(n)\), the integer \(n\) is
an initial segment of the factorisation of \(m\). The tests
\eqref{eq:criterion} hold up to its last prime, and the next test fails.
So \(n\) is the integer constructed above. For practical \(n\) we have
\(\sigma(n)\ge2n-1\). This is clear for \(n=1\), and for \(n>1\) the
proper divisors of \(n\) represent \(n-1\). Hence
\(r\ge P^-(r)>\theta(n)\ge2n\) if \(r>1\).
\end{proof}

We call \(n\) the \emph{practical part} of \(m\). Since \(\theta(1)=2\),
every practical number greater than \(1\) is even, and \(2\) is the only
practical prime.

\subsection{Counting practical numbers}
We use three estimates of Pomerance and Weingartner \cite{PW}. Their
hypotheses on the function \(\theta\) are the inequality
\(\theta(mn)\le Cm^A\theta(n)\), which they verify for
\(\theta=\sigma+1\) with \(A=2\) and \(C=1\) \cite[(2)]{PW}, and a growth
condition which follows from Gronwall's bound \cite{Gronwall}
\begin{equation}\label{eq:gronwall}
 \sigma(n)\ll n\log\log(3n).
\end{equation}
First, by \cite[Proposition 1]{PW} with \(y=x\) and \(z=1\) and by
\cite[Corollary 5]{PW}, after a change of the constants for bounded \(t\),
\begin{equation}\label{eq:PW}
 B(t)\ll\frac{t}{\log(\eu t)},\qquad
 B_\sigma(t):=\sum_{n\in\B,\ n\le t}\frac{\sigma(n)}{n}
 \ll\frac{t}{\log(\eu t)}\qquad(t\ge1).
\end{equation}
Second, by \cite[Corollary 4]{PW} with \(z=1\), for every real \(\alpha\)
\begin{equation}\label{eq:PWsmooth}
 \sum_{\substack{n\in\B,\ n\le t\\P^+(n)\le y}}
 \Bigl(\frac{\sigma(n)}{n}\Bigr)^{\alpha}
 \ll_\alpha\frac{t}{\log(2t)}\exp\Bigl(-\frac{\log t}{3\log y}\Bigr)
 \qquad(t\ge1,\ y\ge2).
\end{equation}
Third, for a constant \(z\ge1\) let \(\B_{z\theta}\) be the set of integers
defined by \eqref{eq:criterion} with \(z\theta\) in place of \(\theta\).
Then \cite[Proposition 1]{PW} gives
\begin{equation}\label{eq:PWz}
 \#\{k\le X:\ k\in\B_{z\theta}\}\ll\frac{X\log(2z)}{\log X}
 \qquad(X\ge2,\ z\ge1),
\end{equation}
and by the first step of the proof of \cite[Corollary 4]{PW}, if
\(kd\in\B\) then \(k\in\B_{d^2\theta}\).

From \eqref{eq:gronwall} and \(\theta(n)\ge n+1\) we get, for all
\(n\ge1\),
\begin{equation}\label{eq:logtheta}
 \tfrac12\log(\eu n)\le\log\theta(n)\le C\log(\eu n),\qquad
 \log\theta(n)=\log n+O\bigl(1+\log\log\log(16n)\bigr).
\end{equation}

\subsection{Primes}
We use Mertens' estimates \cite[Theorem 3.4]{Kouk} in the following
forms, for \(t\ge2\),
\begin{equation}\label{eq:mertens}
 \sum_{p\le t}\frac{\log p}{p}=\log t+O(1),\quad
 \sum_{p\le t}\frac1p=\log\log t+b+O\Bigl(\frac1{\log t}\Bigr),\quad
 \prod_{p\le t}\Bigl(1-\frac1p\Bigr)
 =\frac{\eu^{-\gamma}}{\log t}\Bigl(1+O\Bigl(\frac1{\log t}\Bigr)\Bigr),
\end{equation}
where \(b\) is a constant. Since the product of \(1-p^{-2}\) converges,
the third estimate shows that \(\prod_{p\le t}(1+1/p)\) has exact order
\(\log(\eu t)\) for \(t\ge1\). We also use the prime number theorem and
the corresponding bound for the M\"obius function
\cite[Theorem 8.1 and Exercise 8.4(d)]{Kouk},
\begin{equation}\label{eq:pnt}
 \pi(x)=\li(x)+O\bigl(x\,\eu^{-c\sqrt{\log x}}\bigr),\qquad
 \sum_{n\le x}\mu(n)\ll x\,\eu^{-c\sqrt{\log x}}\qquad(x\ge2).
\end{equation}

\subsection{Dickman's function}
Dickman's function satisfies \cite[(14.28) and (14.29)]{Kouk}
\begin{equation}\label{eq:dickman}
 u\rho(u)=\int_{u-1}^{u}\rho(v)\dd v\qquad(u\ge1).
\end{equation}

\begin{lemma}\label{lem:dickman}
The function \(\rho\) is positive and nonincreasing on \([0,\infty)\), and
\[
 \rho(u)\le\frac{1}{\Gamma(u+1)},\qquad
 \rho(u)\le\frac{1}{\lfloor u\rfloor!}\qquad(u\ge0).
\]
The first inequality is an equality at \(u=0\) and at \(u=1\).
\end{lemma}
\begin{proof}
If \(\rho\) had a zero, the least zero \(u_0\) would be greater than \(1\),
and \eqref{eq:dickman} would give
\(0=u_0\rho(u_0)=\int_{u_0-1}^{u_0}\rho(v)\dd v>0\). So \(\rho>0\), and
\(\rho'(u)=-\rho(u-1)/u<0\) for \(u>1\). Since \(\rho\) is nonincreasing,
\eqref{eq:dickman} gives \(\rho(u)\le\rho(u-1)/u\) for \(u\ge1\). On
\([0,1]\) we have \(\rho(u)=1\le1/\Gamma(u+1)\), because
\(\Gamma(u+1)\le1\) there. Induction on the integer part of \(u\) now
gives \(\rho(u)\le1/(u\Gamma(u))=1/\Gamma(u+1)\), and the same induction
gives \(\rho(u)\le1/\lfloor u\rfloor!\).
\end{proof}

\section{Sifted Liouville sums and the kernel}\label{sec:sifted}
Let \(\omega\) be the function on the real line with \(\omega(u)=0\) for
\(u<1\), continuous on \([1,\infty)\), such that
\begin{equation}\label{eq:omega}
 u\,\omega(u)=-1\quad(1\le u\le2),\qquad
 \bigl(u\,\omega(u)\bigr)'=-\omega(u-1)\quad(u>2).
\end{equation}
This is the function \(\omega_z\) of \cite[(2.1)]{TW} at \(z=-1\).

\begin{lemma}\label{lem:kernel}
For \(u\ge1\) we have \(\omega(u)=-\rho(u-1)/u\). Hence \(\omega\) is
continuous and negative on \([1,\infty)\), and
\(|\omega(u)|\le u^{-1}\min\{1,1/\Gamma(u)\}\), that is,
\(|\omega(u)|\le1/u\) and \(|\omega(u)|\le1/(u\Gamma(u))\). On \((1,2)\)
and on \((2,\infty)\) the function \(\omega\) is continuously
differentiable, with
\[
 \omega'(u)=\frac{\rho(u-1)}{u^2}+\frac{\rho(u-2)}{u(u-1)}\ge0,
\]
where the second term is absent on \((1,2)\), and
\begin{equation}\label{eq:omegadecay}
 |\omega(u)|+u\,|\omega'(u)|\ll u^{-4}\qquad(u\ge1).
\end{equation}
At \(u=1\) the derivative in \eqref{eq:omegadecay} is the right
derivative, and at \(u=2\) it is either of the one-sided derivatives. The
function \(\omega\) jumps from \(0\) to \(-1\) at \(u=1\) and has a corner
at \(u=2\).
\end{lemma}
\begin{proof}
Put \(R(u)=-(u+1)\,\omega(u+1)\) for \(u\ge0\). Then \(R=1\) on \([0,1]\),
and for \(u>1\) the equation \eqref{eq:omega} gives
\(R'(u)=\omega(u)=-R(u-1)/u\). This is Dickman's equation with the same
initial values, so \(R=\rho\). The two bounds for \(|\omega(u)|\) are the
inequalities \(\rho(u-1)\le\rho(0)=1\) and \(\rho(u-1)\le1/\Gamma(u)\) of
Lemma~\ref{lem:dickman}. Neither of them implies the other, since
\(\Gamma\) is strictly convex on \((0,\infty)\) with
\(\Gamma(1)=\Gamma(2)=1\), so that \(\Gamma(u)<1\) for \(1<u<2\) and
\(\Gamma(u)>1\) for \(u>2\). The remaining assertions follow from
\(\rho'(v)=-\rho(v-1)/v\) and from Lemma~\ref{lem:dickman}.
\end{proof}

For \(X\ge1\) and \(y\ge2\) let
\[
 \Phi(X,y)=\sum_{r\le X,\ P^-(r)>y}\lambda(r).
\]
The term \(r=1\) is included.

\begin{lemma}\label{lem:sifted}
For \(2\le y\le X\) and \(u=\log X/\log y\) we have
\[
 \Phi(X,y)-1=\frac{X\,\omega(u)}{\log y}
 +O\Bigl(\frac{y}{\log y}+\frac{X}{u^4\log^2y}
 +\frac{X}{\log^{10}(3X)}\Bigr).
\]
\end{lemma}
\begin{proof}
For bounded \(X\) every term is \(O(1)\). Let \(X\) be large and put
\(Y_1=\exp\bigl(C_1(\log\log3X)^2\bigr)\), where \(C_1\) is an absolute
constant to be chosen. We first prove, for all \(2\le y\le X\),
\begin{equation}\label{eq:siftedfull}
 \Phi(X,y)-1=\frac{X\,\omega(u)}{\log y}
 +O\Bigl(\frac{y}{\log y}+\frac{X}{u^4\log^2y}
 +X\log(3X)\,\eu^{-c\sqrt{\log y}}+\frac{X}{y}\Bigr).
\end{equation}

\emph{Step 1.} Let \(\cP\) be the counting measure of the primes in
\((y,X]\), and let \(\cP^{*k}(X)\) be the number of ordered \(k\)-tuples of
such primes with product at most \(X\), where \(\cP^{*0}(X)=1\). An integer
\(r\le X\) with \(P^-(r)>y\), with \(k\) prime factors counted with
multiplicity and with exponents \(a_1,\ldots,a_j\), arises from
\(k!/(a_1!\cdots a_j!)\) such tuples. So
\[
 \sum_{k\ge0}\frac{(-1)^k}{k!}\,\cP^{*k}(X)
 =\sum_{r\le X,\ P^-(r)>y}\frac{\lambda(r)}{a_1!\cdots a_j!}
 =\Phi(X,y)+O\Bigl(\frac Xy\Bigr).
\]
The difference is supported on the \(r\) divisible by \(p^2\) for some
\(p>y\), and there are at most \(X\sum_{p>y}p^{-2}\ll X/y\) of them.

\emph{Step 2.} Let \(\cQ\) be the measure \(\dd t/\log t\) on \((y,X]\),
and define \(\cQ^{*k}(X)\) as the \(\cQ^{\otimes k}\)-measure of the set of
\(k\)-tuples with product at most \(X\). For \(y\le T\le X\) the prime
number theorem \eqref{eq:pnt} gives
\(|\cP((y,T])-\cQ((y,T])|\ll T\eu^{-c\sqrt{\log y}}\). Write
\[
 \cP^{\otimes k}-\cQ^{\otimes k}=\sum_{j=1}^{k}
 \cP^{\otimes(j-1)}\otimes(\cP-\cQ)\otimes\cQ^{\otimes(k-j)}
\]
and, in the \(j\)-th term, integrate first over the \(j\)-th variable. If
\(d\) is the product of the other \(k-1\) variables, this variable ranges
over \((y,X/d]\), an interval which is empty if \(X/d<y\). So the inner
integral is \(\ll(X/d)\eu^{-c\sqrt{\log y}}\). Integrating \(1/d\) over the
other variables gives
\[
 \bigl|\cP^{*k}(X)-\cQ^{*k}(X)\bigr|
 \ll kX\eu^{-c\sqrt{\log y}}M_0^{k-1},
\]
where, by \eqref{eq:mertens},
\[
 M_0:=\max\Bigl(\sum_{y<p\le X}\frac1p,\ \int_y^X\frac{\dd t}{t\log t}\Bigr)
 \le\log\log(3X)+C_0 .
\]
Hence
\[
 \sum_{k\ge1}\frac{1}{k!}\bigl|\cP^{*k}(X)-\cQ^{*k}(X)\bigr|
 \ll X\eu^{-c\sqrt{\log y}}\,\eu^{M_0}
 \ll X\log(3X)\,\eu^{-c\sqrt{\log y}},
\]
with constants independent of \(u\).

\emph{Step 3.} With \(t=y^v\) the measure \(\cQ\) becomes
\(y^vh(v)\dd v\) on \(1<v\le u\), where \(h(v)=\ind_{v\ge1}/v\). So
\(\cQ^{*k}(X)=\int_0^uy^vh^{*k}(v)\dd v\), with the additive convolution
power \(h^{*k}\), and
\[
 \sum_{k\ge0}\frac{(-1)^k}{k!}\,\cQ^{*k}(X)=1+\int_1^uy^v\,W(v)\dd v,
 \qquad W:=\sum_{k\ge1}\frac{(-1)^k}{k!}\,h^{*k}.
\]
The sum defining \(W\) is finite on bounded sets, because \(h^{*k}\) is
supported on \([k,\infty)\). By symmetry
\(v\,h^{*k}(v)=k\,\bigl((vh)*h^{*(k-1)}\bigr)(v)\), and
\(v\,h(v)=\ind_{v\ge1}\). Summing over \(k\) we get
\[
 v\,W(v)=-\ind_{v\ge1}-\int_1^{v-1}W(t)\dd t,
\]
where the integral is \(0\) for \(v<2\). So \(vW(v)=-1\) on \([1,2]\) and
\((vW(v))'=-W(v-1)\) for \(v>2\), that is, \(W=\omega\).

\emph{Step 4.} We integrate by parts, using that \(\omega\) is continuous
and piecewise continuously differentiable on \([1,\infty)\) and that
\(\omega(1)=-1\),
\[
 1+\int_1^uy^v\omega(v)\dd v
 =1+\frac{X\omega(u)+y}{\log y}-\frac{1}{\log y}\int_1^uy^v\omega'(v)\dd v .
\]
The last integral is \(\ll Xu^{-4}/\log y\). Indeed, on
\(v\ge\max(1,u/2)\) we have \(0\le\omega'(v)\ll u^{-4}\) by
\eqref{eq:omegadecay}. The part \(v<u/2\), which is present if \(u>2\), is
\(\ll\sqrt X/\log y\ll Xu^{-4}/\log y\), because \(u\le\log X/\log2\).
Steps 1 to 4 together give \eqref{eq:siftedfull}.

Now let \(y\ge Y_1\). If \(C_1\) is chosen so large that
\(c\sqrt{C_1}\ge11\), the last two terms of \eqref{eq:siftedfull} are
\(\ll X/\log^{10}(3X)\), and the lemma follows in this range.

Finally let \(y<Y_1\). Let \(P(y)\) be the product of the primes up to
\(y\) and \(L(t)=\sum_{m\le t}\lambda(m)\). Expanding the condition
\(\gcd(r,P(y))=1\) by the M\"obius function and using
\(\lambda(dm)=\lambda(d)\lambda(m)\) and \(\mu(d)\lambda(d)=1\) for
squarefree \(d\), we get
\[
 \Phi(X,y)=\sum_{d\mid P(y)}L(X/d).
\]
From \(\lambda(n)=\sum_{k^2\mid n}\mu(n/k^2)\) and \eqref{eq:pnt} we have
\(L(t)\ll t\,\eu^{-c\sqrt{\log2t}}\) for \(t\ge1\). To see this, split the
sum over \(k\) at \(k=t^{1/4}\). The part \(k\le t^{1/4}\) is
\(\ll t\,\eu^{-c\sqrt{\log2t}}\) by \eqref{eq:pnt}, and the part
\(k>t^{1/4}\) is \(\ll t^{3/4}\). For \(d\le\sqrt X\) this gives a total
\[
 \ll X\eu^{-c\sqrt{\log X}}\sum_{d\mid P(y)}\frac1d
 \ll X(\log y)\,\eu^{-c\sqrt{\log X}} .
\]
For \(d>\sqrt X\) we use \(|L(X/d)|\le X/d\) and Rankin's device with
\(\eta=1/\log y\),
\[
 \sum_{d\mid P(y),\ d>\sqrt X}\frac1d
 \le X^{-\eta/2}\prod_{p\le y}\bigl(1+p^{-1+\eta}\bigr)
 \ll(\log y)^{\eu}\,\eu^{-u/2}.
\]
Here \(u>\log X/(C_1(\log\log3X)^2)\), so
\(\Phi(X,y)\ll X/\log^{10}(3X)\). Also
\(X|\omega(u)|/\log y\ll Xu^{-20}\ll X/\log^{10}(3X)\) by
Lemma~\ref{lem:kernel}. So in this range both sides of the asserted
formula are within its error term.
\end{proof}

For \(y\ge\exp(49(\log\log3X)^2)\), Lemma~\ref{lem:sifted} also follows
from the estimate of Tenenbaum and Weingartner \cite[Theorem 2.2]{TW} at
\(z=-1\), which reads
\[
 \Phi(X,y)=\frac{X\omega(u)+y}{\log y}
 +O\Bigl(\frac{X}{\log^2y}\bigl(u^{-4}+(\log X)^3\eu^{-\sqrt{\log y}}\bigr)
 \Bigr)\qquad(2\le y\le X).
\]

\section{The Volterra equation}\label{sec:volterra}
In Sections~\ref{sec:volterra} to~\ref{sec:beta1} the letter \(n\) always
denotes a practical number. Put
\[
 \beta(x)=\frac{L_\B(x)}{x},\qquad b_n=\frac{\sigma(n)}{n}\ge1 .
\]
By \eqref{eq:PW} we have \(|\beta(x)|\le B(x)/x\ll1/\log(\eu x)\) for
\(x\ge1\). The aim of this section is the integral equation
\eqref{eq:volterra} for \(\beta\).

\subsection{The functional equation}
Let \(L(x)=\sum_{m\le x}\lambda(m)\). By Lemma~\ref{lem:factor} and the
complete multiplicativity of \(\lambda\),
\(L(x)=\sum_{n\le x}\lambda(n)\,\Phi(x/n,\theta(n))\), and
\(\Phi(x/n,\theta(n))=1\) when \(\theta(n)\ge x/n\ge1\). So, for
\(x\ge1\),
\begin{equation}\label{eq:functional}
 x\beta(x)=L(x)-\sum_{n\theta(n)\le x}\lambda(n)
 \bigl(\Phi(x/n,\theta(n))-1\bigr).
\end{equation}
The terms with \(n\theta(n)=x\) vanish. They are kept because
Lemma~\ref{lem:sifted}, applied with \(u=1\), turns each of them into the
corresponding term of \eqref{eq:beta2} below, with \(\omega(1)=-1\), plus
an admissible error.

In the sum we have \(n<\sqrt x\), since \(\theta(n)>n\), so
\(\log(x/n)>\tfrac12\log x\). We insert Lemma~\ref{lem:sifted} with
\(X=x/n\), \(y=\theta(n)\) and \(u_n=\log(x/n)/\log\theta(n)\). The
condition \(2\le y\le X\) holds, and \(u_n=1\) is allowed. The three error
terms contribute as follows. First, by \eqref{eq:logtheta} and
\(\theta(n)\le2\sigma(n)\),
\[
 \sum_{n\theta(n)\le x}\frac{\theta(n)}{\log\theta(n)}
 \ll\sum_{n<\sqrt x}\frac{\sigma(n)}{\log(\eu n)}
 \ll\frac{x}{\log^2(\eu x)} .
\]
For the last step note that \(t/\log(\eu t)\) increases, so that
\begin{equation}\label{eq:sigmasum}
 \sum_{n\le N}\frac{\sigma(n)}{\log(\eu n)}
 \le\frac{N}{\log(\eu N)}\,B_\sigma(N)\ll\frac{N^2}{\log^2(\eu N)}
 \qquad(N\ge1)
\end{equation}
by \eqref{eq:PW}, and take \(N=\sqrt x\). Second, by \eqref{eq:logtheta},
\[
 \sum_{n<\sqrt x}\frac xn\,\frac{(\log\theta(n))^2}{\log^4(x/n)}
 \ll\frac{x}{\log^4(\eu x)}\sum_{n<\sqrt x}\frac{\log^2(\eu n)}{n}
 \ll\frac{x}{\log^2(\eu x)},
\]
because partial summation with \(B(t)\ll t/\log(\eu t)\) gives
\(\sum_{n\le N}\log^2(\eu n)/n\ll\log^2(\eu N)\). Third,
\[
 \sum_{n<\sqrt x}\frac{x/n}{\log^{10}(3x/n)}\ll\frac{x}{\log^{9}(\eu x)},
 \qquad L(x)\ll\frac{x}{\log^{9}(\eu x)} .
\]
Since \(\omega(u_n)=0\) when \(n\theta(n)>x\), we obtain, for \(x\ge1\),
\begin{equation}\label{eq:beta2}
 \beta(x)=-\sum_{n\in\B}\frac{\lambda(n)}{n\log\theta(n)}\,
 \omega\Bigl(\frac{\log(x/n)}{\log\theta(n)}\Bigr)
 +O\Bigl(\frac{1}{\log^2(\eu x)}\Bigr).
\end{equation}

\subsection{Replacing \texorpdfstring{\(\theta(n)\)}{theta(n)} by
\texorpdfstring{\(\eu n\)}{en}}
Let \(\ell_n=\log\theta(n)\), \(\ell_n^0=\log(\eu n)\) and
\(\xi_n=\log(x/n)\). Since \(b_n<\theta(n)/n\le2b_n\), we have
\begin{equation}\label{eq:elldiff}
 |\ell_n-\ell_n^0|=\Bigl|\log\frac{\theta(n)}{n}-1\Bigr|
 \le1+\log(2b_n)\le2b_n .
\end{equation}
Also \(\min(\ell_n,\ell_n^0)\ge\tfrac12\log(\eu n)\) and
\(\max(\ell_n,\ell_n^0)\le C\log(\eu n)\) by \eqref{eq:logtheta}. We
compare
\[
 \kappa=\frac{\omega(\xi_n/\ell_n)}{\ell_n}\qquad\text{with}\qquad
 \kappa_0=\frac{\omega(\xi_n/\ell_n^0)}{\ell_n^0}
\]
in three cases.

\emph{Case A:} \(\xi_n\ge\max(\ell_n,\ell_n^0)\). The function
\(\ell\mapsto\omega(\xi/\ell)/\ell\) is continuous and piecewise
continuously differentiable between the two values. If the corner
\(\xi/\ell=2\) lies between them, we integrate the derivative across it.
The derivative is \(-(u\omega'(u)+\omega(u))/\ell^2\ll u^{-4}/\ell^2\),
with \(u=\xi/\ell\ge1\), by \eqref{eq:omegadecay}. In this case
\(n\le\sqrt{x/\eu}\), \(\xi_n\ge\tfrac12\log(\eu x)\) and
\(\ell\ll\log(\eu n)\), so by \eqref{eq:elldiff}
\[
 |\kappa-\kappa_0|\ll\frac{b_n\log^2(\eu n)}{\log^4(\eu x)} .
\]
Partial summation with \(B_\sigma(t)\ll t/\log(\eu t)\) gives
\[
 \sum_{n\le N}\frac{b_n\log^2(\eu n)}{n}\ll\log^2(\eu N)\qquad(N\ge1).
\]
So the sum of \(|\kappa-\kappa_0|/n\) over the \(n\) of this case is
\(\ll1/\log^2(\eu x)\).

\emph{Case B:} \(\xi_n<\min(\ell_n,\ell_n^0)\). Then
\(\kappa=\kappa_0=0\).

\emph{Case C:} \(\min(\ell_n,\ell_n^0)\le\xi_n<\max(\ell_n,\ell_n^0)\).
One of \(\kappa\), \(\kappa_0\) is zero and \(|\omega|\le1\), so
\(|\kappa-\kappa_0|\le1/\min(\ell_n,\ell_n^0)\le2/\log(\eu n)\). The two
inequalities say that \(n<\sqrt x\) and that
\(x<n\max(\theta(n),\eu n)\le3n\sigma(n)\). Therefore, by
\eqref{eq:sigmasum},
\[
 \sum_{n\text{ in Case C}}\frac{1}{n\log(\eu n)}
 \le\frac3x\sum_{n<\sqrt x}\frac{\sigma(n)}{\log(\eu n)}
 \ll\frac{1}{\log^2(\eu x)} .
\]

Hence, with
\[
 v(t)=\frac{\log(\eu x)}{\log(\eu t)}-1=\frac{\log(x/t)}{\log(\eu t)},
 \qquad g_x(t)=\frac{\omega(v(t))}{t\log(\eu t)},
\]
we have, for \(x\ge1\),
\begin{equation}\label{eq:beta3}
 \beta(x)=-\sum_{n\in\B}\lambda(n)\,g_x(n)
 +O\Bigl(\frac{1}{\log^2(\eu x)}\Bigr).
\end{equation}
In Cases A and C we used the average bound \eqref{eq:PW} for
\(\sigma(n)/n\) over the practical numbers. The pointwise bound
\eqref{eq:gronwall} would lose a factor \(\log\log\log x\) here.

\subsection{Summation by parts}
The function \(g_x\) vanishes for \(t>T:=\sqrt{x/\eu}\), where \(v(t)<1\).
It is continuous and piecewise continuously differentiable on \([1,T]\),
and \(g_x(T)=-1/(T\log(\eu T))\). For \(1\le x<\eu\) the sum in
\eqref{eq:beta3} is empty, and \eqref{eq:beta4} below is the statement
\(\beta(x)=O(1)\). For \(x\ge\eu\),
\[
 \sum_{n\in\B}\lambda(n)\,g_x(n)
 =g_x(T)\,T\beta(T)-\int_1^Tt\beta(t)\,g_x'(t)\dd t .
\]
The first term is \(\ll1/\log^2(\eu x)\). Since
\(v'(t)=-(v+1)/(t\log(\eu t))\),
\[
 g_x'(t)=-\frac{1}{t^2\log(\eu t)}
 \Bigl[\omega(v)\Bigl(1+\frac{1}{\log(\eu t)}\Bigr)
 +\frac{(v+1)\,\omega'(v)}{\log(\eu t)}\Bigr],\qquad v=v(t).
\]
By \eqref{eq:omegadecay} and \(|\beta(t)|\ll1/\log(\eu t)\), the terms
with the factor \(1/\log(\eu t)\) contribute
\[
 \ll\int_1^T\frac{1}{\log(\eu t)}
 \Bigl(\frac{\log(\eu t)}{\log(\eu x)}\Bigr)^3
 \frac{\dd t}{t\log^2(\eu t)}\ll\frac{1}{\log^2(\eu x)} .
\]
Therefore, for \(x\ge1\),
\begin{equation}\label{eq:beta4}
 \beta(x)=-\int_1^\infty\beta(t)\,
 \omega\Bigl(\frac{\log(\eu x)}{\log(\eu t)}-1\Bigr)
 \frac{\dd t}{t\log(\eu t)}+O\Bigl(\frac{1}{\log^2(\eu x)}\Bigr).
\end{equation}

\subsection{The equation on the scale
\texorpdfstring{\(\log\log(\eu x)\)}{log log(ex)}}
Put \(\eu^w=\log(\eu x)\) and \(\eu^u=\log(\eu t)\), and define
\[
 G(w)=\beta\bigl(\exp(\eu^w-1)\bigr),\qquad M(w)=\omega(\eu^w-1)
 \qquad(w\ge0).
\]
So \(M=0\) on \([0,\log2)\) and
\(M(w)=-\rho(\eu^w-2)/(\eu^w-1)\) for \(w\ge\log2\). Since
\(\dd t/(t\log(\eu t))=\dd u\), the equation \eqref{eq:beta4} reads
\begin{equation}\label{eq:volterra}
 G(w)=-\int_0^wG(u)\,M(w-u)\dd u+E(w)\qquad(w\ge0),
\end{equation}
where the function \(E\) is defined by this equation and satisfies
\begin{equation}\label{eq:Ebound}
 |E(w)|\le C\eu^{-2w},\qquad\text{and}\qquad|G(w)|\ll\eu^{-w}
 \qquad(w\ge0).
\end{equation}
The function \(E\) is bounded and measurable. The kernel \(M(w-u)\)
vanishes unless \(w-u\ge\log2\).

\section{Zeros of \texorpdfstring{\(F\)}{F} and the solution of the
equation}\label{sec:solution}

\subsection{The transform of the kernel}
Let \(\widehat M(s)=\int_0^\infty M(w)\,\eu^{-sw}\dd w\). The
substitution \(v=\eu^w-1\) and Lemma~\ref{lem:kernel} give
\[
 \widehat M(s)=\int_1^\infty\omega(v)\,(v+1)^{-s-1}\dd v
 =-\int_0^\infty\rho(u)\,(u+2)^{-s-1}\,\frac{\dd u}{u+1},
\]
which is an entire function by Lemma~\ref{lem:dickman}. So
\(F=1+\widehat M\), with \(F\) as in \eqref{eq:F}. We note three
properties.

\emph{(a)} For \(\Re s\ge1\) we have, using \(|\omega(v)|\le1/v\),
\[
 |\widehat M(s)|\le\int_1^\infty\frac{\dd v}{v(v+1)^2}
 =\log2-\tfrac12<\tfrac15 .
\]
So \(F\) has no zero in this half-plane.

\emph{(b)} We have \(F(-1)=0\) and \(F'(-1)=1\). Indeed
\((u+1)\rho'(u+1)=-\rho(u)\), so
\[
 \int_0^\infty\rho(u)\,\frac{\dd u}{u+1}
 =-\int_0^\infty\rho'(u+1)\dd u=\rho(1)=1,
\]
which is \(F(-1)=0\). One more integration by parts gives
\[
 F'(-1)=\int_0^\infty\rho(u)\log(u+2)\,\frac{\dd u}{u+1}
 =\log2+\int_1^\infty\rho(t)\,\frac{\dd t}{t+1}
 =\log2+(1-\log2)=1 .
\]
The value \(F(-1)=0\) can also be read off from the Laplace transform of
\(\rho\) \cite[Exercise 14.10]{Kouk}.

\emph{(c)} One integration by parts, with \(\omega(1)=-1\), gives
\[
 \widehat M(s)=-\frac{2^{-s}}{s}
 +\frac1s\int_1^\infty\omega'(v)\,(v+1)^{-s}\dd v\qquad(s\ne0).
\]
The corner of \(\omega\) at \(v=2\) gives no boundary term, as \(\omega\)
has no jump there. Since \(\omega'\ge0\), it follows that
\begin{equation}\label{eq:T0}
 |\widehat M(s)|\le\frac{T_0}{|s|}\quad(\Re s\ge-\tfrac52,\ s\ne0),
 \qquad T_0:=2^{5/2}+V,\quad
 V:=\int_1^\infty\omega'(v)\,(v+1)^{5/2}\dd v .
\end{equation}
The integral \(V\) is finite by \eqref{eq:omegadecay}. Its value is
\(V=17.4636\ldots\), so that \(T_0=23.1205\ldots\)
(Appendix~\ref{sec:certificate}). Only the finiteness of \(T_0\) is used
in this section.

\subsection{The resolvent}
In this subsection \(*\) denotes the convolution on the half-line,
\((f*g)(w)=\int_0^wf(u)g(w-u)\dd u\). Put
\[
 H=\sum_{k\ge1}(-1)^{k-1}M^{*k}.
\]
Since \(|M|\le1\), we have \(|M^{*k}(w)|\le w^{k-1}/(k-1)!\). So the series
converges, \(|H(w)|\le\eu^w\), and \(H\) is a locally bounded solution of
\(H=M-H*M\). A locally bounded solution of an equation \(G=-G*M+E\) is
unique, by induction on successive intervals of length \(\log2\), because
\(M\) vanishes on \([0,\log2)\). Hence the function \(G\) of
\eqref{eq:volterra} is given by
\begin{equation}\label{eq:resolvent}
 G=E-E*H .
\end{equation}
To check this, note that
\(-(E-E*H)*M+E=E-E*M+E*(H*M)\) and \(H*M=M-H\).

Write \(H=M+H_1\) with \(H_1=-M*H\). The function \(H_1\) is continuous,
because \(M\) is locally integrable and \(H\) is locally bounded. For
\(\Re s>2\) the Laplace transforms satisfy
\[
 \widehat H=\frac{\widehat M}{F},\qquad
 \widehat{H_1}=-\frac{\widehat M^{\,2}}{F} .
\]
The right side of the second formula continues \(\widehat{H_1}\) to a
meromorphic function on the complex plane. By \eqref{eq:T0}, for
\(\Re s\ge-5/2\) and \(|s|\ge2T_0\),
\begin{equation}\label{eq:H1decay}
 |F(s)|\ge\tfrac12,\qquad
 \bigl|\widehat{H_1}(s)\bigr|\le\frac{2T_0^2}{|s|^2} .
\end{equation}
By Proposition~\ref{prop:zeros}, \(\widehat{H_1}\) has in the half-plane
\(\Re s\ge-5/2\) exactly the three simple poles \(-1\), \(\rho_1\) and
\(\overline{\rho_1}\). At a simple zero \(s_0\) of \(F\) we have
\(\widehat M(s_0)=-1\), so the residue of
\(\widehat{H_1}(s)\,\eu^{sw}\) at \(s_0\) is
\[
 r(s_0)\,\eu^{s_0w},\qquad r(s_0):=-\frac{1}{F'(s_0)} .
\]

\begin{lemma}\label{lem:H}
For \(w\ge0\),
\[
 H(w)=r(-1)\,\eu^{-w}+2\Re\bigl[r(\rho_1)\,\eu^{\rho_1w}\bigr]
 +O\bigl(\eu^{-5w/2}\bigr),
\]
and \(r(-1)=-1\).
\end{lemma}
\begin{proof}
The function \(H_1\) is continuous, and by \eqref{eq:H1decay} and property
(a) its transform is \(O((1+|s|)^{-2})\) on the line \(\Re s=3\). So the inversion integral over
this line converges absolutely and represents \(H_1(w)\) for every
\(w\ge0\). We move the line of integration to \(\Re s=-5/2\). The bound
\eqref{eq:H1decay} holds in the whole strip \(-5/2\le\Re s\le3\) for
\(|s|\ge2T_0\), so the integrals over the horizontal segments tend to
\(0\) at fixed \(w\). On the line \(\Re s=-5/2\) the function \(F\) has no
zero, by Proposition~\ref{prop:zeros}. Hence the integrand is bounded on
the compact part of this line, and the integral over the line is
\(O(\eu^{-5w/2})\). The residues at the three poles give the main terms,
and \(r(\overline{\rho_1})=\overline{r(\rho_1)}\) because \(F\) is real on
the real axis. Finally \(M(w)\ll\eu^{-5w/2}\) by
Lemma~\ref{lem:kernel}, so the formula for \(H_1\) holds for \(H\) as
well, also at the jump of \(M\) at \(w=\log2\). The value \(r(-1)=-1\)
comes from property (b).
\end{proof}

\subsection{The asymptotic expansion of \texorpdfstring{\(G\)}{G}}
Let \(\widehat E(s)=\int_0^\infty E(u)\,\eu^{-su}\dd u\). By
\eqref{eq:Ebound} this integral converges absolutely for \(\Re s>-2\).
The point \(\rho_1\) lies in this half-plane, with the margin
\begin{equation}\label{eq:margin}
 2+\Re\rho_1=0.0035324791599\ldots>0 .
\end{equation}

\begin{proposition}\label{prop:G}
For \(w\ge0\),
\[
 G(w)=\beta_1\,\eu^{-w}+\Re\bigl[c_1\,\eu^{\rho_1w}\bigr]
 +O\bigl(\eu^{-2w}\bigr),
\]
where \(\beta_1=\widehat E(-1)\) is real and
\(c_1=2\widehat E(\rho_1)/F'(\rho_1)\). Equivalently, for \(x\ge1\),
\begin{equation}\label{eq:betaexpansion}
 \beta(x)=\frac{\beta_1}{\log(\eu x)}
 +\Re\bigl[c_1(\log \eu x)^{\rho_1}\bigr]
 +O\Bigl(\frac{1}{\log^2(\eu x)}\Bigr).
\end{equation}
\end{proposition}
\begin{proof}
We insert Lemma~\ref{lem:H} into \eqref{eq:resolvent} and use
\(|E(u)|\le C\eu^{-2u}\). First,
\[
 \int_0^wE(u)\,\eu^{-(w-u)}\dd u
 =\eu^{-w}\bigl(\widehat E(-1)+O(\eu^{-w})\bigr).
\]
Second,
\[
 \int_0^wE(u)\,\eu^{\rho_1(w-u)}\dd u
 =\eu^{\rho_1w}\,\widehat E(\rho_1)+O\bigl(\eu^{-2w}\bigr),
\]
because \(\int_w^\infty|E(u)|\,\eu^{-\Re\rho_1u}\dd u
\le C\eu^{-(2+\Re\rho_1)w}/(2+\Re\rho_1)\). The small margin
\eqref{eq:margin} enters only through the absolute constant
\(1/(2+\Re\rho_1)=283.08\ldots\) in this term. Third,
\[
 \int_0^w|E(u)|\,\eu^{-5(w-u)/2}\dd u\ll\eu^{-2w}.
\]
Since \(E\) is real, we obtain
\(G(w)=-r(-1)\widehat E(-1)\eu^{-w}
-2\Re[r(\rho_1)\widehat E(\rho_1)\eu^{\rho_1w}]+O(\eu^{-2w})\). This is
the assertion, because \(r(s_0)=-1/F'(s_0)\) and \(F'(-1)=1\). The second
form follows from \(\eu^w=\log(\eu x)\).
\end{proof}

\section{Removing the term of order
\texorpdfstring{\(x/\log x\)}{x/log x}}\label{sec:beta1}
By \eqref{eq:betaexpansion}, Theorem~\ref{thm:liouville} follows once we
know that \(\beta_1=0\). We prove this by letting \(s\to1\) in a Dirichlet
series identity. The identity is the analogue at \(z=-1\) of
\cite[Lemma 7.4]{TW}, which is stated for \(|z-1|\le1/2\), and the
argument takes the place of \cite[Lemma 7.5]{TW}, which is stated for
\(z\) near \(1\).

\begin{lemma}\label{lem:dirichlet}
For real \(s>1\),
\begin{equation}\label{eq:dirichlet}
 1=\sum_{n\in\B}\frac{\lambda(n)}{n^{s}}\,P_s(\theta(n)),\qquad
 P_s(y):=\prod_{p\le y}\bigl(1+p^{-s}\bigr).
\end{equation}
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:factor} and absolute convergence,
\[
 \prod_p\bigl(1+p^{-s}\bigr)^{-1}=\sum_{m\ge1}\frac{\lambda(m)}{m^s}
 =\sum_{n\in\B}\frac{\lambda(n)}{n^s}
 \prod_{p>\theta(n)}\bigl(1+p^{-s}\bigr)^{-1}.
\]
Multiplying by \(\prod_p(1+p^{-s})\), which is finite and not zero, gives
the claim.
\end{proof}

\begin{proposition}\label{prop:beta1}
We have \(\beta_1=0\).
\end{proposition}
\begin{proof}
Let \(s=1+\eta\) with \(0<\eta\le1\). We first replace \(\theta(n)\) by
\(n\) in \eqref{eq:dirichlet}. By \eqref{eq:logtheta} there is a constant
\(C\) such that
\(\Lambda(n):=C\log\log\log(16n)+C\ge|\log\theta(n)-\log(\eu n)|\). For
\(n\ge2\), Mertens' estimate \eqref{eq:mertens} gives
\[
 \sum_{n<p\le\theta(n)}\frac1p
 \ll\frac{1+\log(\theta(n)/n)}{\log(\eu n)}
 \ll\frac{\Lambda(n)}{\log(\eu n)},
\]
which is bounded, and \(P_s(n)\ll\log(\eu n)\) uniformly in \(\eta\). So
\[
 0\le P_s(\theta(n))-P_s(n)
 \le P_s(n)\Bigl(\exp\Bigl(\sum_{n<p\le\theta(n)}\frac1p\Bigr)-1\Bigr)
 \ll\Lambda(n),
\]
and this also holds for \(n=1\). By partial summation with
\eqref{eq:PW}, the change in \eqref{eq:dirichlet} is
\(\ll\sum_n\Lambda(n)\,n^{-1-\eta}\ll\log^2(2/\eta)\).

Next put \(\psi_s(t)=t^{-s}P_s(t)\). The functions \(L_\B\) and \(\psi_s\)
are both right-continuous. When a jump of \(L_\B\) meets a jump of
\(\psi_s\), integration by parts pairs the jump of \(\psi_s\) with the
left limit of \(L_\B\). So, with \(L_\B(1^-)=0\) and a vanishing boundary
term at infinity,
\begin{equation}\label{eq:stieltjes}
 \sum_{n\in\B}\lambda(n)\,\psi_s(n)
 =-\int_1^\infty L_\B(t^-)\dd\psi_s(t)
 =s\int_1^\infty\beta(t)\,t^{-s}P_s(t)\dd t
 -\sum_pL_\B(p^-)\,p^{-2s}P_s(p^-).
\end{equation}
Here we used that the jump of \(\psi_s\) at a prime \(p\) is
\(p^{-s}(P_s(p)-P_s(p^-))=p^{-2s}P_s(p^-)\). The left limit matters only
at \(p=2\), the one prime in \(\B\), where \(L_\B(2^-)=1\) and
\(L_\B(2)=0\). Since \(|L_\B(p^-)|\ll p/\log(\eu p)\) and
\(P_s(p^-)\ll\log(\eu p)\), the last sum in \eqref{eq:stieltjes} is
\(\ll\sum_pp^{-1-2\eta}\ll\log(2/\eta)\).

By \eqref{eq:betaexpansion} we can write
\(\beta(t)=\beta_1/\log(\eu t)+r(t)\) with
\(r(t)\ll(\log \eu t)^{-3/2}\). As \(P_s(t)\ll\log(\eu t)\), the
contribution of \(r\) to the integral in \eqref{eq:stieltjes} is
\[
 \ll\int_1^\infty t^{-1-\eta}(\log \eu t)^{-1/2}\dd t\ll\eta^{-1/2}.
\]
For \(t\le\eu^{1/\eta}\) we have, by \eqref{eq:mertens},
\[
 \sum_{p\le t}\bigl(p^{-1}-p^{-1-\eta}\bigr)
 \le\eta\sum_{p\le t}\frac{\log p}{p}\le1+C\eta,
\]
hence \(P_s(t)\ge c\log(\eu t)\), and also \(t^{-\eta}\ge1/\eu\). So
\[
 s\int_1^\infty t^{-s}P_s(t)\,\frac{\dd t}{\log(\eu t)}
 \ge\frac{c}{\eu}\int_1^{\eu^{1/\eta}}\frac{\dd t}{t}=\frac{c}{\eu\,\eta}.
\]
Altogether \eqref{eq:dirichlet} becomes
\[
 1=\beta_1\cdot s\int_1^\infty t^{-s}P_s(t)\,\frac{\dd t}{\log(\eu t)}
 +O\bigl(\eta^{-1/2}+\log^2(2/\eta)\bigr),
\]
where the factor of \(\beta_1\) is at least \(c/(\eu\,\eta)\). Letting
\(\eta\to0\) we get \(\beta_1=0\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:liouville}]
Combine \eqref{eq:betaexpansion} with Proposition~\ref{prop:beta1} and
multiply by \(x\).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:parity}]
The main term of Theorem~\ref{thm:liouville} is at most
\(|c_1|x(\log \eu x)^{\Re\rho_1}\) in modulus, and
\(-2<\Re\rho_1<-1.99646\) by Proposition~\ref{prop:zeros}. The difference
of the two counts is \(L_\B(x)\), and \(B(x)\gg x/\log x\) for \(x\ge2\) by
\eqref{eq:count}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:signs}]
Dividing the formula of Theorem~\ref{thm:liouville} by
\(x(\log \eu x)^{\Re\rho_1}\) gives (i), with the remainder
\(O(\eu^{-(2+\Re\rho_1)w})\), and \(2+\Re\rho_1>0.0035\) by
\eqref{eq:margin}. At the points where \(\gamma_1w+\varphi=k\pi\) the left
side of (i) is \((-1)^k|c_1|+o(1)\), which gives (ii). For (iii), let
\(\delta\) be the distance from \(\gamma_1w+\varphi\) to the nearest
number of the form \((k+\tfrac12)\pi\). Then
\(|\cos(\gamma_1w+\varphi)|\ge2\delta/\pi\). If
\(\delta\ge K\eu^{-0.0035w}\) and \(K\) is large enough, the cosine term in
(i) is larger in modulus than the remainder.
\end{proof}

\begin{remark}[The margin]\label{rem:margin}
The main term of Theorem~\ref{thm:liouville} is at most
\(|c_1|x(\log \eu x)^{\Re\rho_1}\) in modulus. If \(c_1\ne0\), it is this
envelope times \(\cos(\gamma_1w+\varphi)\), in the notation of
Corollary~\ref{cor:signs}. Every error term in Section~\ref{sec:volterra}
is \(O(1/\log^2(\eu x))\) in the normalisation of \(\beta(x)\), that is,
\(O(x/\log^2(\eu x))\) in the normalisation of \(L_\B(x)\). The margin
\eqref{eq:margin} between the two exponents is positive but small, and
the proof gives no effective point from which the envelope of the
oscillating term exceeds the bound for the remainder. To see the
oscillation dominate at accessible \(x\) one might look at second-order
terms in Lemma~\ref{lem:sifted} and at cancellation in the sums over \(n\)
of Section~\ref{sec:volterra}. We have not examined whether this is
necessary or sufficient.
\end{remark}

\section{Practical shifted primes: the constant}\label{sec:constant}

\subsection{The limit and the series}
From here on \(h\) is a fixed odd integer, and \(\Sing_h\) is the weight
\eqref{eq:sing}. For \(m\ge1\) let
\[
 B_m(y)=\#\{b\in\B:\ b\le y,\ m\mid b\}.
\]
Weingartner \cite[Corollary 3 and the display preceding it]{WSW} proved
that for each fixed \(m\)
\begin{equation}\label{eq:rm}
 B_m(y)=\frac{c_0r_my}{\log y}\Bigl(1+O_m\Bigl(\frac{1}{\log y}\Bigr)\Bigr),
\end{equation}
with constants \(r_m\ge0\), and numerical values of \(r_m\) for small \(m\)
are given in \cite[Table 2]{WSW}.
For each fixed \(m\), Cui \cite[Theorem 1.2]{Cui} proved the second-order
formula
\[
 B_m(y)=c_0r_m\li(y)-M_m\int_2^y\frac{\dd t}{(\log t)^2}
 +o_m\Bigl(\frac{y}{(\log y)^2}\Bigr),
\]
where \(M_m\) is an explicit absolutely convergent series in the constants
\(c_0r_n\).

\begin{proof}[Proof of Theorem~\ref{thm:constant}]
Put
\[
 A_h(y)=\sum_{b\in\B,\ 2\le b\le y}\Sing_h(b).
\]
Every practical \(b\ge2\) is even. For even \(b\) coprime to \(h\) we have
\[
 \prod_{p>2,\ p\mid b}\frac{p-1}{p-2}
 =\sum_{\substack{d\mid b\\d\text{ odd, squarefree}}}\frac{1}{\varphi_2(d)},
\]
every such \(d\) is coprime to \(h\), and the condition \(\gcd(b,h)=1\)
is detected by \(\sum_{e\mid\gcd(b,\rad(h))}\mu(e)\). Hence
\begin{equation}\label{eq:Ah}
 A_h(y)=2C_2\prod_{p\mid h}\frac{p-1}{p-2}
 \sum_{\substack{d\text{ odd, squarefree}\\ \gcd(d,h)=1}}
 \frac{1}{\varphi_2(d)}\sum_{e\mid\rad(h)}\mu(e)\,B_{de}(y)+O_h(1),
\end{equation}
where the term \(O_h(1)\) accounts for \(b=1\).

For each fixed \(m\) we have \(B_m(y)\log y/y\to c_0r_m\) by
\eqref{eq:rm}. For all \(m\le y/2\), the two facts recalled around
\eqref{eq:PWz} give
\[
 B_m(y)\le\#\{k\le y/m:\ k\in\B_{m^2\theta}\}
 \ll\frac ym\cdot\frac{\log(2m)}{\log(2y/m)},
\]
and \(B_m(y)\le y/m\) always. Since
\(\varphi_2(d)\ge d/3^{\nu(d)}\), the series
\(\sum_d\log(2d)/(d\varphi_2(d))\) over the odd squarefree \(d\) converges.
For \(de\le\sqrt y\) the term of \((\log y/y)A_h(y)\) belonging to
\((d,e)\) is \(\ll\log(2de)/(de\,\varphi_2(d))\), a summable majorant which
does not depend on \(y\). The terms with \(de>\sqrt y\) contribute
\[
 \ll_h\log y\sum_{d>\sqrt y/|h|}\frac{1}{d\,\varphi_2(d)},
\]
which tends to \(0\). By dominated convergence the limit \(C_h\) exists
and equals the series \eqref{eq:series}, which converges absolutely.

The inner sum \(\sum_{e\mid\rad(h)}\mu(e)B_{de}(y)\) counts the practical
\(b\le y\) divisible by \(d\) and coprime to \(h\). So each term of the
series \eqref{eq:series} is nonnegative, being a limit of proportions.
The term \(d=1\) is positive. Indeed \cite[Lemma 5]{PW}, applied to
\(|h|\) with \(p_0=2\), gives \(\gg_hx/\log x\) practical numbers coprime
to \(h\) in \((x/2,x]\), while \(B(x)\sim c_0x/\log x\). Hence \(C_h>0\).
The remaining assertions of the theorem are clear from
\eqref{eq:series}.
\end{proof}

\subsection{The heuristic and the prediction}
The weight \(\Sing_h(n)\) arises as follows. Let \(n\) be an even
practical number coprime to \(h\). Then \(n+h\) is odd, and it is not
divisible by any odd prime \(p\mid n\). For a prime \(p\nmid nh\),
Weingartner's equidistribution theorem \cite[Corollary 1]{WSW} says that
the practical numbers with a given greatest common divisor with the
modulus are equidistributed over the corresponding residue classes. So,
among the practical numbers not divisible by \(p\), the congruence
\(n+h\equiv0\pmod p\) has frequency \(1/(p-1)\). For \(p\mid h\) with
\(p\nmid n\) it never holds. Dividing the probabilities that
\(p\nmid n+h\) by \(1-1/p\) gives the local factors
\[
 2\quad(p=2),\qquad\frac{p}{p-1}\quad(p\mid nh,\ p>2),\qquad
 \frac{p(p-2)}{(p-1)^2}\quad(p\nmid nh),
\]
and their product is \(\Sing_h(n)\). If \(\gcd(n,h)>1\), then \(n+h\) is
composite or bounded. Treating the primality of \(n+h\) as an event of
probability \(\Sing_h(n)/\log(n+h)\) leads to the prediction
\(S_h(x)\approx P_h(x)\), with \(P_h\) as in \eqref{eq:Ph}. The step from
the frequencies modulo fixed primes to the primality of \(n+h\) is the
heuristic one.

\begin{lemma}\label{lem:Ph}
As \(x\to\infty\) we have \(P_h(x)\sim C_hx/(\log x)^2\).
\end{lemma}
\begin{proof}
By Theorem~\ref{thm:constant}, \(A_h(t)=(C_h+o(1))\,t/\log t\). Partial
summation gives
\[
 \sum_{n\in\B,\ 1<n\le x}\frac{\Sing_h(n)}{\log n}
 =\frac{A_h(x)}{\log x}+\int_2^x\frac{A_h(t)}{t\log^2t}\dd t
 =(C_h+o(1))\frac{x}{(\log x)^2}.
\]
Replacing \(\log n\) by \(\log(n+h)\) and the range \(1<n\le x\) by
\(2\le n+h\le x\) changes the sum by \(O_h(1)\). For the first change
this holds because
\(|1/\log(n+h)-1/\log n|\ll|h|/(n\log^2n)\) and
\(\sum_n\Sing_h(n)/(n\log^2n)\) converges. The second change moves at
most \(|h|\) terms near \(x\), each of which is
\(\ll_h\log\log x/\log x\), and finitely many small \(n\).
\end{proof}

In \eqref{eq:Ph} the condition \(2\le n+h\) excludes the terms in which
\(\log(n+h)\) would vanish or be undefined. Since \(n\) is even and \(h\)
is odd, it means \(n+h\ge3\).

\section{The upper bound}\label{sec:upper}
In this section \(b\) denotes a practical number and \(q\) a prime. Let
\[
 \Bs=\{b\in\B:\ b\text{ even},\ \gcd(b,h)=1\},\qquad
 w_h(b)=\frac1b\prod_{\substack{2<q\le\theta(b)\\q\nmid bh}}\frac{q-2}{q-1}
 \quad(b\in\Bs).
\]

\subsection{The decomposition}
For \(b\in\B\) let \(N_b(x)\) be the number of primes \(p\le x\) with
\(p-h\ge1\) such that \(b\) is the practical part of \(p-h\) and
\(p-h\ne b\). In other words \(b\mid p-h\), \((p-h)/b>1\) and
\(P^-((p-h)/b)>\theta(b)\). By Lemma~\ref{lem:factor},
\begin{equation}\label{eq:decomp}
 S_h(x)=\#\{p\le x:\ p-h\ge1\}-\sum_{b\in\B}N_b(x)
 \le\pi(x)-\sum_{b\in\Bs,\ b\le y}N_b(x)
\end{equation}
for every \(y\). The equality is exact, and each prime is counted by at
most one \(N_b\).

\subsection{The weights}
The weights \(w_h(b)\) are the densities with which the sieve predicts
\(N_b(x)/\li(x)\). Their total mass is \(1\).

\begin{lemma}\label{lem:mass}
We have \(\sum_{b\in\Bs}w_h(b)=1\).
\end{lemma}
\begin{proof}
Fix \(Z\ge3\). Let \((v_q)_{q\le Z}\) be independent random variables with
the following laws. For \(q=2\), \(v_2=j\) with probability \(2^{-j}\) for
\(j\ge1\). For odd \(q\nmid h\), \(v_q=0\) with probability
\((q-2)/(q-1)\) and \(v_q=j\) with probability \(q^{-j}\) for \(j\ge1\).
For \(q\mid h\), \(v_q=0\). Put \(N=\prod_{q\le Z}q^{v_q}\). This is an
even integer coprime to \(h\), and its practical part \(b(N)\) belongs to
\(\Bs\) and satisfies \(P^+(b(N))\le Z\). Let \(b_0\in\Bs\) with
\(P^+(b_0)\le Z\). By Lemma~\ref{lem:factor} the event \(b(N)=b_0\)
occurs exactly when \(v_q\) equals the exponent of \(q\) in \(b_0\) for
all \(q\le\min(\theta(b_0),Z)\), since then all prime factors of
\(N/b_0\) lie in \((\theta(b_0),Z]\), and conversely. By independence its
probability is
\[
 w_{h,Z}(b_0):=\frac{1}{b_0}
 \prod_{\substack{2<q\le\min(\theta(b_0),Z)\\q\nmid b_0h}}\frac{q-2}{q-1}.
\]
These events are disjoint and exhaust the probability space, so
\begin{equation}\label{eq:massZ}
 \sum_{b\in\Bs,\ P^+(b)\le Z}w_{h,Z}(b)=1\qquad(Z\ge3).
\end{equation}
If \(\theta(b)\le Z\), then \(w_{h,Z}(b)=w_h(b)\) and the condition
\(P^+(b)\le Z\) holds automatically. If \(\theta(b)>Z\), then
\(b\ge\sqrt Z\), because \(\sigma(b)+1\le b^2\) for \(b\ge2\), and by
\eqref{eq:mertens}
\[
 w_{h,Z}(b)\le\frac1b\prod_{2<q\le Z}\frac{q-2}{q-1}
 \prod_{q>2,\ q\mid bh}\frac{q-1}{q-2}
 \ll_h\frac{(\sigma(b)/b)^3}{b\log Z},
\]
where we used \((q-1)/(q-2)\le(1+1/q)^3\) for \(q\ge3\). By
\eqref{eq:PWsmooth} with \(\alpha=3\) and \(y=Z\) and by partial
summation,
\[
 \sum_{\substack{b\ge\sqrt Z\\P^+(b)\le Z}}\frac{(\sigma(b)/b)^3}{b}
 \ll\int_{\sqrt Z}^\infty\exp\Bigl(-\frac{\log t}{3\log Z}\Bigr)
 \frac{\dd t}{t\log t}
 =\int_{1/2}^\infty\eu^{-v/3}\,\frac{\dd v}{v}\ll1 .
\]
So \eqref{eq:massZ} gives
\(1=\sum_{b\in\Bs,\,\theta(b)\le Z}w_h(b)+O_h(1/\log Z)\), and the lemma
follows on letting \(Z\to\infty\).
\end{proof}

The laws of the \(v_q\) are the limiting laws of the exponent of \(q\) in
\(p-h\) as \(p\) runs over the primes. This motivates the construction and
is not used in the proof, which does not involve primes \(p\) at all.

\begin{lemma}\label{lem:weights}
Let \(b\in\Bs\).
\begin{enumerate}
\item[\textup{(a)}] If \(\theta(b)\) is at least the largest prime factor
of \(h\), or if \(|h|=1\), then
\[
 w_h(b)=\frac{\eu^{-\gamma}\,\Sing_h(b)}{b\log\theta(b)}
 \Bigl(1+O\Bigl(\frac{1}{\log b}\Bigr)\Bigr),
\]
with an absolute implied constant.
\item[\textup{(b)}] We have
\(w_h(b)\ll_h(\sigma(b)/b)^3/(b\log2b)\).
\end{enumerate}
\end{lemma}
\begin{proof}
For \(z\ge3\), by \eqref{eq:mertens},
\[
 \prod_{2<q\le z}\frac{q-2}{q-1}
 =\prod_{2<q\le z}\Bigl(1-\frac1q\Bigr)
 \prod_{2<q\le z}\frac{q(q-2)}{(q-1)^2}
 =\frac{2\eu^{-\gamma}}{\log z}\Bigl(1+O\Bigl(\frac{1}{\log z}\Bigr)\Bigr)
 \,C_2\Bigl(1+O\Bigl(\frac1z\Bigr)\Bigr).
\]
Take \(z=\theta(b)\) and divide by the factors at the odd primes
\(q\mid bh\). Under the assumption of (a) all of them are at most
\(\theta(b)\), and (a) follows. Part (b) is proved in the same way as the
bound for \(w_{h,Z}(b)\) in the proof of Lemma~\ref{lem:mass}.
\end{proof}

\begin{lemma}\label{lem:sums}
\begin{enumerate}
\item[\textup{(a)}] For all \(y\ge2\) we have
\(\sum_{b\in\Bs,\ b>y}w_h(b)\ll_h1/\log y\).
\item[\textup{(b)}] Let \(0<\alpha_1<\alpha_2<\infty\) and let \(\Psi\) be
a bounded Riemann integrable function on \([\alpha_1,\alpha_2]\). As
\(D\to\infty\),
\[
 \sum_{\substack{b\in\Bs\\D^{\alpha_1}<b\le D^{\alpha_2}}}
 w_h(b)\,\Psi\Bigl(\frac{\log b}{\log D}\Bigr)
 =\frac{\eu^{-\gamma}C_h}{\log D}
 \Bigl(\int_{\alpha_1}^{\alpha_2}\Psi(\alpha)\,\frac{\dd\alpha}{\alpha^2}
 +o(1)\Bigr),
\]
and
\[
 \sum_{b\in\Bs,\ b>D^{\alpha_1}}w_h(b)
 =\frac{\eu^{-\gamma}C_h}{\log D}\Bigl(\frac{1}{\alpha_1}+o(1)\Bigr).
\]
\end{enumerate}
\end{lemma}
\begin{proof}
(a) By Lemma~\ref{lem:weights}(b), by \eqref{eq:PWsmooth} with \(\alpha=3\)
and \(y=t\), and by partial summation,
\[
 \sum_{b>y}\frac{(\sigma(b)/b)^3}{b\log2b}
 \ll\int_y^\infty\frac{\dd t}{t\log^2t}\ll\frac{1}{\log y}.
\]

(b) By Lemma~\ref{lem:weights}(a) and \eqref{eq:logtheta} we have
\(w_h(b)=\eu^{-\gamma}\Sing_h(b)(1+o(1))/(b\log b)\) uniformly for
\(b\ge D^{\alpha_1}\). The sum \(A_h(t)\) of the proof of
Theorem~\ref{thm:constant} satisfies \(A_h(t)=(C_h+o(1))\,t/\log t\), and
\(\Sing_h(b)=0\) for the even \(b\) outside \(\Bs\). So partial summation
gives
\begin{align*}
 \sum_{y<b\le y'}\frac{\Sing_h(b)}{b\log b}
 &=\Bigl[\frac{A_h(t)}{t\log t}\Bigr]_{y}^{y'}
 +\int_y^{y'}\frac{A_h(t)\,(1+\log t)}{t^2\log^2t}\dd t\\
 &=(C_h+o(1))\Bigl(\frac{1}{\log y}-\frac{1}{\log y'}\Bigr)
 +O\Bigl(\frac{1}{\log^2y}\Bigr),
\end{align*}
uniformly in \(y'>y\) as \(y\to\infty\). With \(y=D^{a}\) and
\(y'=D^{a'}\) this is the first assertion for the indicator function of
an interval \((a,a']\). The case of a step function follows by linearity.
A Riemann integrable \(\Psi\) is squeezed between step functions, and the
weights are nonnegative. The second assertion is the case
\(y'\to\infty\).
\end{proof}

\subsection{Sieve estimates}
We use two sieve estimates for a finite list \(\mathcal A\) of positive
integers and a finite set \(\cP\) of primes. In both, \(X>0\), and \(g\) is
a multiplicative function with \(0<g(p)<1\) for \(p\in\cP\) such that the
number of elements of \(\mathcal A\) divisible by \(d\) is
\(Xg(d)+r_d\) for every squarefree \(d\) composed of primes of \(\cP\).

The first is the fundamental lemma in the form of
\cite[Theorem 18.11(a)]{Kouk}, for dimension one. Suppose that
\begin{equation}\label{eq:axiom2}
 \prod_{p\in\cP,\ y_1<p\le y_2}(1-g(p))^{-1}
 \le\Bigl(1+\frac{K}{\log y_1}\Bigr)\frac{\log y_2}{\log y_1}
 \qquad(3/2\le y_1\le y_2\le\max\cP).
\end{equation}
Then, with \(y=\max\cP\) and uniformly for \(u\ge1\), the number
\(S(\mathcal A,\cP)\) of elements of \(\mathcal A\) divisible by no prime
of \(\cP\) satisfies
\begin{equation}\label{eq:FL}
 S(\mathcal A,\cP)=\bigl(1+O_K(u^{-u/2})\bigr)X\prod_{p\in\cP}(1-g(p))
 +O\Bigl(\sum_{d\le y^u}|r_d|\Bigr),
\end{equation}
where \(d\) runs over the squarefree integers composed of primes of
\(\cP\).

The second is the sieve of dimension one in the form of Iwaniec
\cite[Theorem 1]{Iwaniec}. Suppose that, for some \(K\ge2\),
\begin{equation}\label{eq:iw13}
 \prod_{p\in\cP,\ w\le p<z}(1-g(p))^{-1}
 <\frac{\log z}{\log w}\Bigl(1+\frac{K}{\log w}\Bigr)
 \qquad(z>w\ge2).
\end{equation}
For \(z\ge2\) put \(V(z)=\prod_{p\in\cP,\,p<z}(1-g(p))\), and let
\(S^{<}(\mathcal A,z)\) be the number of elements of \(\mathcal A\)
divisible by no prime \(p<z\) of \(\cP\). Then for all \(y\ge z\ge2\), with
\(s=\log y/\log z\),
\begin{align}
 S^{<}(\mathcal A,z)&<XV(z)\bigl\{F_1(s)+\eu^{\sqrt K}Q(s)(\log y)^{-1/3}\bigr\}
 +\sum_{d<y}|r_d|,\label{eq:iwupper}\\
 S^{<}(\mathcal A,z)&>XV(z)\bigl\{f_1(s)-\eu^{\sqrt K}Q(s)(\log y)^{-1/3}\bigr\}
 -\sum_{d<y}|r_d|,\label{eq:iwlower}
\end{align}
where \(d\) runs over the squarefree integers composed of primes \(p<z\)
of \(\cP\). Here \(Q(s)<\exp\{-s\log s+s\log\log3s+O(s)\}\) for
\(s\ge1\), so that \(Q\) is bounded on \([1,\infty)\), and the implied
constants are absolute. We put
\[
 \varepsilon(D')=\eu^{\sqrt K}\sup_{s\ge1}Q(s)\,(\log D')^{-1/3},
\]
which tends to \(0\) as \(D'\to\infty\), uniformly over all sieve problems
with the same \(K\). Note that the sifting primes in \eqref{eq:iwupper}
and \eqref{eq:iwlower} are the \(p<z\), with strict inequality.

The functions \(F_1\) and \(f_1\) are the upper and lower functions of the
sieve of dimension one, written with an index to distinguish them from
the function \(F\) of \eqref{eq:F}. They are the continuous solutions of
\begin{equation}\label{eq:sievefunctions}
\begin{aligned}
 sF_1(s)&=2\eu^{\gamma}\quad(0<s\le3),&\qquad
 \bigl(sF_1(s)\bigr)'&=f_1(s-1)\quad(s>3),\\
 f_1(s)&=0\quad(0<s\le2),&\qquad
 \bigl(sf_1(s)\bigr)'&=F_1(s-1)\quad(s>2).
\end{aligned}
\end{equation}
The function \(F_1\) is decreasing, \(f_1\) is increasing,
\(0<f_1(s)<1<F_1(s)\) for \(s>2\), and
\(F_1(s)=1+O(\eu^{-s})\), \(f_1(s)=1+O(\eu^{-s})\) (see
\cite[pp.~172--173 and Table 2]{Iwaniec} and \cite[\S5]{JR}).

\begin{lemma}\label{lem:integrals}
We have
\[
 \int_2^\infty\bigl(1-f_1(s)\bigr)\dd s=2\eu^{\gamma}-3=0.56214\ldots,
 \qquad\int_1^\infty\bigl(F_1(s)-1\bigr)\dd s=2 .
\]
\end{lemma}
\begin{proof}
The equation \((sF_1(s))'=f_1(s-1)\) holds for all \(s>1\), since both
sides vanish on \((1,3]\). So
\(\frac{\dd}{\dd s}[s(F_1(s)-1)]=f_1(s-1)-1\). We integrate from \(1\) to
infinity. Since \(s(F_1(s)-1)\to0\) and \(F_1(1)=2\eu^\gamma\),
\[
 2\eu^\gamma-1=\int_0^\infty\bigl(1-f_1(u)\bigr)\dd u
 =2+\int_2^\infty\bigl(1-f_1(u)\bigr)\dd u .
\]
Likewise \(\frac{\dd}{\dd s}[s(f_1(s)-1)]=F_1(s-1)-1\) for \(s>2\).
Integrating from \(2\) to infinity, with \(f_1(2)=0\), gives
\(2=\int_1^\infty(F_1(u)-1)\dd u\).
\end{proof}

\subsection{The sieve problems}
Assume \(\sH(\vartheta)\) and let \(D=x^{\vartheta}(\log x)^{-\Delta}\),
where \(\Delta\) will be chosen in Subsection~\ref{sub:remainders}. Put
\[
 c_h=\pi(|h|)+1,\qquad
 \cE(x,k)=\max_{\gcd(a,k)=1}\Bigl|\pi(x,k,a)-\frac{\li(x)}{\varphi(k)}\Bigr| .
\]
For \(b\in\Bs\) let \(\mathcal A_b\) be the list of the integers
\(m=(p-h)/b\), where \(p\) runs over the primes with \(|h|<p\le x\),
\(p\equiv h\pmod b\) and \(m\ge2\). Then
\begin{equation}\label{eq:NbS}
 N_b(x)\ge S(\mathcal A_b,\theta(b))
 :=\#\{m\in\mathcal A_b:\ P^-(m)>\theta(b)\}.
\end{equation}
Let \(e\) be squarefree. If \(\gcd(e,h)>1\), no element of
\(\mathcal A_b\) is divisible by \(e\), because a common prime factor of
\(e\) and \(h\) would divide \(p\), and \(p>|h|\). If \(\gcd(e,h)=1\), then
\begin{equation}\label{eq:divcount}
 \#\{m\in\mathcal A_b:\ e\mid m\}
 =\frac{\li(x)}{\varphi(b)}\,g_b(e)+r_b(e),\qquad
 g_b(e)=\frac{\varphi(b)}{\varphi(be)},\qquad
 |r_b(e)|\le\cE(x,be)+c_h .
\end{equation}
Indeed the left side differs from \(\pi(x,be,h)\) by at most \(c_h\). The
primes counted by \(\pi(x,be,h)\) and not on the left are the
\(p\le|h|\), of which there are at most \(\pi(|h|)\), and the \(p>|h|\)
with \((p-h)/b\le1\). For \(p>|h|\) the integer \((p-h)/b\) is at least
\(1\), so only \(p=h+b\) remains. This bound is uniform in \(b\) and
\(e\).

So \(\mathcal A_b\) is a sieve problem with \(X=X_b:=\li(x)/\varphi(b)\),
with the set of sifting primes \(\{q:\ q\nmid h\}\) and with the density
\(g_b\), which is multiplicative on squarefree \(e\) coprime to \(h\), with
\[
 g_b(q)=\frac1q\quad(q\mid b),\qquad
 g_b(q)=\frac{1}{q-1}\quad(q\nmid bh).
\]
Since \(b\) is even, \(g_b(2)=1/2\), and \(g_b(q)\le1/(q-1)\) for odd
\(q\). Hence, for an odd prime \(q\nmid h\),
\[
 (1-g_b(q))^{-1}\le\frac{q-1}{q-2}
 =\Bigl(1-\frac1q\Bigr)^{-1}\frac{(q-1)^2}{q(q-2)},
\]
and \((1-g_b(2))^{-1}=(1-\tfrac12)^{-1}\). By \eqref{eq:mertens}, and
because \(\prod_{q>w}(q-1)^2/(q(q-2))=1+O(1/w)\), the conditions
\eqref{eq:axiom2} and \eqref{eq:iw13} hold with an absolute constant
\(K\ge2\), for every \(b\in\Bs\). Finally, since every prime factor of
\(b\) is at most \(\theta(b)\),
\begin{equation}\label{eq:XV}
 X_b\prod_{q\le\theta(b),\ q\nmid h}(1-g_b(q))
 =\frac{\li(x)}{\varphi(b)}\prod_{q\mid b}\Bigl(1-\frac1q\Bigr)
 \prod_{\substack{q\le\theta(b)\\q\nmid bh}}\Bigl(1-\frac{1}{q-1}\Bigr)
 =\li(x)\,w_h(b).
\end{equation}

Put
\[
 u_b=\frac{\log(D/b)}{\log(\theta(b)+1)},\qquad
 R_b=\sum_{e<D/b}4^{\nu(e)}\bigl(\cE(x,be)+c_h\bigr),
\]
where \(e\) runs over the squarefree integers composed of primes
\(q\le\theta(b)\) with \(q\nmid h\). We apply \eqref{eq:FL} with the set of
primes \(\{q\le\theta(b):\ q\nmid h\}\) and with \(u=u_b\ge1\). The largest
of these primes is \(y\le\theta(b)<\theta(b)+1\), so
\(y^{u_b}<(\theta(b)+1)^{u_b}=D/b\), and every \(d\) in the remainder sum
is less than \(D/b\). With \eqref{eq:NbS} and \eqref{eq:XV} this gives,
for an absolute constant \(K_1\) and all \(b\in\Bs\) with \(u_b\ge1\),
\begin{equation}\label{eq:FLb}
 \bigl|S(\mathcal A_b,\theta(b))-\li(x)\,w_h(b)\bigr|
 \le K_1\,\li(x)\,w_h(b)\,u_b^{-u_b/2}+K_1R_b .
\end{equation}
Only the lower bound for \(S(\mathcal A_b,\theta(b))\) is needed for
Theorem~\ref{thm:upper}.

Next we apply \eqref{eq:iwlower} with \(y=D/b\) and \(z=\theta(b)+1\), so
that \(s=u_b\). The primes \(q<z\) are the primes \(q\le\theta(b)\), so
\(V(z)X_b=\li(x)w_h(b)\) by \eqref{eq:XV} and \(S^{<}(\mathcal A_b,z)\) is
the count in \eqref{eq:NbS}. For \(b\le D^{1/2}\) the level \(D/b\) is at least
\(D^{1/2}\). With
\(\varepsilon^*(x):=\sup_{D'\ge D^{1/2}}\varepsilon(D')\), which tends to
\(0\), we get for all \(b\in\Bs\) with \(b\le D^{1/2}\)
\begin{equation}\label{eq:LSb}
 N_b(x)\ge\li(x)\,w_h(b)\bigl(f_1(u_b)-\varepsilon^*(x)\bigr)-R_b .
\end{equation}
For \(u_b<2\) the right side is at most \(0\), and \(N_b(x)\ge0\). For
\(u_b\ge2\) we have \(y\ge z\ge2\) as required, and the remainder of
\eqref{eq:iwlower}, which carries no weight, is at most \(R_b\).

\subsection{The remainders}\label{sub:remainders}
Put \(a(k)=\tau(k)\,4^{\nu(k)}\). Every \(k<D\) is of the form \(be\) in at
most \(\tau(k)\) ways, and \(4^{\nu(e)}\le4^{\nu(k)}\) for \(e\mid k\). So,
for any set of \(b\),
\[
 \sum_bR_b\le\sum_{k<D}a(k)\bigl(\cE(x,k)+c_h\bigr)=\Sigma_1+c_h\Sigma_2,
 \qquad\Sigma_1:=\sum_{k<D}a(k)\,\cE(x,k),\quad
 \Sigma_2:=\sum_{k<D}a(k).
\]
We use three elementary facts. First, \(\cE(x,k)\ll x/\varphi(k)\) for
\(k\le x\), since \(\pi(x,k,a)\le x/k+1\). Second,
\[
 \sum_{k\le D}\frac{a(k)^2}{\varphi(k)}\ll(\log2D)^{K_2},\qquad K_2=64 .
\]
Indeed \(a^2\) is multiplicative with \(a(p)^2/\varphi(p)=64/(p-1)\) and
\(\sum_{j\ge2}a(p^j)^2/\varphi(p^j)\ll p^{-2}\), so the sum is at most
\(\prod_{p\le D}(1+64/(p-1)+O(p^{-2}))\). Third,
\(\sum_{k\le D}\varphi(k)\le D^2\).

Let \(A>0\). By the Cauchy--Schwarz inequality, the first two facts, and
\(\sH(\vartheta)\) with an exponent \(A'\) in place of \(A\), which
requires \(\Delta\ge\Delta(A')\),
\[
 \Sigma_1\le\Bigl(\sum_{k<D}\cE(x,k)\Bigr)^{1/2}
 \Bigl(\sum_{k<D}a(k)^2\,\cE(x,k)\Bigr)^{1/2}
 \ll\bigl(x(\log x)^{-A'}\bigr)^{1/2}\bigl(x(\log x)^{K_2}\bigr)^{1/2}.
\]
By the Cauchy--Schwarz inequality and the last two facts, for large
\(x\),
\[
 \Sigma_2\le\Bigl(\sum_{k<D}\frac{a(k)^2}{\varphi(k)}\Bigr)^{1/2}
 \Bigl(\sum_{k<D}\varphi(k)\Bigr)^{1/2}
 \ll D(\log2D)^{K_2/2}\le x(\log x)^{K_2/2-\Delta}.
\]
We choose first \(A'\ge2A+K_2+2\) and then
\(\Delta\ge\max(\Delta(A'),A+K_2/2+1)\). Enlarging \(\Delta\) keeps the
bound \eqref{eq:H}, since the sum only loses nonnegative terms. With
this choice
\begin{equation}\label{eq:remainders}
 \sum_bR_b\ll_{A,h}\frac{x}{(\log x)^{A+1}}\ll\frac{\li(x)}{(\log x)^{A}},
\end{equation}
and the prime number theorem \eqref{eq:pnt} gives
\(\pi(x)=\li(x)(1+O_A((\log x)^{-A}))\). The term \(c_h\Sigma_2\) comes
from the primes lost in \eqref{eq:divcount}. At \(\vartheta=1\) it is
small only because of the factor \((\log x)^{-\Delta}\) in \(D\).

\subsection{Proof of Theorem~\ref{thm:upper}}
Fix an integer \(S_0\ge16\) and take \(A=2\) in \eqref{eq:remainders}. In
\eqref{eq:decomp} we take \(y=D^{1/2}\). We use \eqref{eq:NbS} and the
lower bound of \eqref{eq:FLb} for \(b\le D^{1/S_0}\), and \eqref{eq:LSb}
for \(D^{1/S_0}<b\le D^{1/2}\). By Lemma~\ref{lem:mass} we may replace
the leading \(1\) in \(\pi(x)=\li(x)(1+O((\log x)^{-2}))\) by
\(\sum_{b\in\Bs}w_h(b)\). This gives
\begin{equation}\label{eq:assembly}
 \frac{S_h(x)}{\li(x)}\le K_1T_1+T_2+T_3+\varepsilon^*(x)\,T_4
 +O\bigl((\log x)^{-2}\bigr),
\end{equation}
where, with all sums over \(b\in\Bs\),
\begin{align*}
 T_1&=\sum_{b\le D^{1/S_0}}w_h(b)\,u_b^{-u_b/2},&
 T_2&=\sum_{D^{1/S_0}<b\le D^{1/2}}w_h(b)\bigl(1-f_1(u_b)\bigr),\\
 T_3&=\sum_{b>D^{1/2}}w_h(b),&
 T_4&=\sum_{b>D^{1/S_0}}w_h(b).
\end{align*}

\emph{The sum \(T_4\).} By Lemma~\ref{lem:sums}(a),
\(T_4\ll_hS_0/\log D\), so \(\varepsilon^*(x)T_4=o(1/\log D)\) for fixed
\(S_0\).

\emph{The sum \(T_3\).} By Lemma~\ref{lem:sums}(b),
\(T_3=(\eu^{-\gamma}C_h/\log D)(2+o(1))\).

\emph{The sum \(T_2\).} For \(D^{1/S_0}<b\le D^{1/2}\) write
\(\alpha=\log b/\log D\in(1/S_0,1/2]\). By \eqref{eq:logtheta},
\(u_b=(1/\alpha-1)(1+o(1))\) uniformly. The function \(f_1\) is uniformly
continuous on \((0,S_0]\) and vanishes on \((0,2]\), so
\(1-f_1(u_b)=1-f_1(1/\alpha-1)+o(1)\) uniformly, and the values
\(u_b<1\) which can occur for \(\alpha\) near \(1/2\) are harmless.
Lemma~\ref{lem:sums}(b) with \(\Psi(\alpha)=1-f_1(1/\alpha-1)\) and the
substitution \(s=1/\alpha-1\) give
\[
 T_2=\frac{\eu^{-\gamma}C_h}{\log D}
 \Bigl(\int_1^{S_0-1}\bigl(1-f_1(s)\bigr)\dd s+o(1)\Bigr)
 =\frac{\eu^{-\gamma}C_h}{\log D}
 \Bigl(1+\int_2^{S_0-1}\bigl(1-f_1(s)\bigr)\dd s+o(1)\Bigr).
\]

\emph{The sum \(T_1\).} Let \(D^{1/(j+1)}<b\le D^{1/j}\) with
\(S_0\le j\le\log D/\log2\). These ranges cover all \(b\ge2\) with
\(b\le D^{1/S_0}\). From \(\theta(b)+1\le b^2+1\) we get
\(\log(\theta(b)+1)\le2\log D/j+1\), so
\[
 u_b\ge\frac{(1-1/j)\log D}{2\log D/j+1}=\frac{j-1}{2+j/\log D}
 \ge\frac{j-1}{3.45}\ge\frac j4,
\]
as \(j\ge16\). In particular \(u_b\ge4\), which justifies the use of
\eqref{eq:FLb}. Since \(u^{-u/2}\) decreases for \(u\ge1\), we have
\(u_b^{-u_b/2}\le(j/4)^{-j/8}\). By Lemma~\ref{lem:sums}(a) the weights of
these \(b\) have total mass \(\ll_h(j+1)/\log D\). If \(D^{1/(j+1)}<2\),
the same bound holds because the total mass of all weights is
\(1<(j+1)/\log D\). Hence
\[
 T_1\ll_h\frac{1}{\log D}\sum_{j\ge S_0}(j+1)\Bigl(\frac j4\Bigr)^{-j/8}
 =:\frac{\eta(S_0)}{\log D},
\]
and \(\eta(S_0)\to0\) as \(S_0\to\infty\).

Inserting these four estimates into \eqref{eq:assembly} we find, for
every fixed \(S_0\ge16\) and with a constant \(K_3\) depending on \(h\),
\[
 \limsup_{x\to\infty}\frac{S_h(x)\log D}{\li(x)}
 \le\eu^{-\gamma}C_h\Bigl(3+\int_2^{S_0-1}\bigl(1-f_1(s)\bigr)\dd s\Bigr)
 +K_3\,\eta(S_0).
\]
We let \(S_0\to\infty\) and use Lemma~\ref{lem:integrals}. The bracket
tends to \(3+(2\eu^\gamma-3)=2\eu^\gamma\). Since
\(\log D\sim\vartheta\log x\) and \(\li(x)\sim x/\log x\), this gives
\[
 \limsup_{x\to\infty}\frac{S_h(x)(\log x)^2}{x}
 \le\frac1\vartheta\,\eu^{-\gamma}C_h\cdot2\eu^{\gamma}
 =\frac{2}{\vartheta}\,C_h .
\]
The unconditional bound \(4C_h\) is the case \(\vartheta=1/2\), and the
bound \(2C_h\) follows by letting \(\vartheta\to1\). This proves
Theorem~\ref{thm:upper}.

In the bracket \(3+(2\eu^\gamma-3)\), the number \(3\) is the mass of the
\(b>D^{1/3}\), for which only the trivial bound \(N_b(x)\ge0\) is
available, and \(2\eu^\gamma-3\) is the loss of the lower bound sieve for
\(b<D^{1/3}\). At \(\vartheta=1/2\) the range \(x^{1/6}<b<x^{1/2}\) is
given up entirely.

\subsection{The level one}
\begin{remark}[The hypothesis \(\sH(1)\) is false]\label{rem:FG}
Friedlander and Granville \cite{FG} showed that for any fixed \(N>0\)
there exist arbitrarily large values of \(a\) and \(x\) for which
\begin{equation}\label{eq:FG}
 \sum_{\substack{q<x/\log^Nx\\ \gcd(q,a)=1}}
 \Bigl|\psi(x,q,a)-\frac{x}{\varphi(q)}\Bigr|\gg_Nx,
\end{equation}
where \(\psi(x,q,a)\) is the sum of the von Mangoldt function over the
integers up to \(x\) in the class \(a\) modulo \(q\). See also
\cite[Remark 18.10]{Kouk}. This contradicts \(\sH(1)\). To see this,
suppose that \(\sH(1)\) holds. Take \(A=2\) and \(\Delta=\Delta(2)\),
enlarged if necessary so that \(\Delta\ge1\), and put \(N=\Delta+2\) and
\(Q=x(\log x)^{-N}\). Let \(a\) be any integer. For
\(x(\log x)^{-2}\le t\le x\) we have \(Q\le t(\log t)^{-\Delta}\), so
\(\sH(1)\) at \(t\) gives \(\sum_{q\le Q}\cE(t,q)\ll t(\log x)^{-2}\). For
\(2\le t<x(\log x)^{-2}\) we have trivially
\(\sum_{q\le Q}\cE(t,q)\ll t\log x+Q\). Let
\(\Theta(x,q,a)=\sum_{p\le x,\ p\equiv a\,(\mathrm{mod}\ q)}\log p\). By
partial summation,
\[
 \Theta(x,q,a)-\frac{x}{\varphi(q)}
 =\Bigl(\pi(x,q,a)-\frac{\li(x)}{\varphi(q)}\Bigr)\log x
 -\int_2^x\Bigl(\pi(t,q,a)-\frac{\li(t)}{\varphi(q)}\Bigr)\frac{\dd t}{t}
 +O\Bigl(\frac{1}{\varphi(q)}\Bigr).
\]
Summing over the \(q\le Q\) coprime to \(a\) and using the two bounds, we
get
\[
 \sum_{q\le Q,\ \gcd(q,a)=1}\Bigl|\Theta(x,q,a)-\frac{x}{\varphi(q)}\Bigr|
 \ll\frac{x}{\log x}.
\]
The difference \(\psi-\Theta\) comes from the prime powers \(p^j\le x\)
with \(j\ge2\). For \(\gcd(a,q)=1\) the congruence \(n^2\equiv a\pmod q\)
has at most \(2^{\nu(q)+1}\) solutions modulo \(q\), so at most
\(2^{\nu(q)+1}(\sqrt x/q+1)\) integers \(n\le\sqrt x\) satisfy it, and the
sum of this bound over \(q\le Q\) is \(\ll\sqrt x(\log x)^2+Q\log x\). The
set \(\mathcal G\) of the prime powers \(p^j\le x\) with \(j\ge3\) has
\(\ll x^{1/3}\) elements. The number \(m_q\) of its elements in the class
\(a\) modulo \(q\) satisfies \(m_q\le1+\binom{m_q}{2}\), and
\[
 \sum_{q\le Q}\binom{m_q}{2}
 \le\sum_{u<u',\ u,u'\in\mathcal G}\tau(u'-u)\ll x^{2/3+\varepsilon}.
\]
Each prime power has weight at most \(\log x\), so
\(\sum_{q\le Q,\,\gcd(q,a)=1}(\psi(x,q,a)-\Theta(x,q,a))
\ll Q(\log x)^2\le x/\log x\). Altogether the left side of \eqref{eq:FG}
is \(\ll x/\log x\) for all large \(x\), uniformly in \(a\), which
contradicts \eqref{eq:FG} for this \(N\).
\end{remark}

So the case \(\vartheta=1\) of Theorem~\ref{thm:upper} rests on a false
hypothesis. The bound \(2C_h\) under the Elliott--Halberstam conjecture is
not affected, since it only uses \(\sH(\vartheta)\) for \(\vartheta<1\).
The next remark compares the factor \(2\) of Theorem~\ref{thm:upper} with
its counterpart for the upper function \(F_1\). It is a comparison of the
two integrals of Lemma~\ref{lem:integrals} and proves nothing about
\(S_h(x)\).

\begin{remark}[The parity interval]\label{rem:parity}
In the proof of Theorem~\ref{thm:upper} the factor \(2\) arose as
\[
 \eu^{-\gamma}\Bigl(2+\int_1^\infty\bigl(1-f_1(s)\bigr)\dd s\Bigr)
 =\eu^{-\gamma}\Bigl(3+\int_2^\infty\bigl(1-f_1(s)\bigr)\dd s\Bigr)=2 .
\]
Here the first \(2\) is the limit of the sum \(T_3\), the mass of the
weights of the \(b>D^{1/2}\), on the scale \(\eu^{-\gamma}C_h/\log D\) of
Lemma~\ref{lem:sums}(b), and the first integral is the limit as
\(S_0\to\infty\) of the coefficient of the sum \(T_2\) on the same scale.
By the second identity of Lemma~\ref{lem:integrals}, the
same expression with the upper function \(F_1\) in place of \(f_1\) has
the value
\begin{equation}\label{eq:parity}
 \eu^{-\gamma}\Bigl(2+\int_1^\infty\bigl(1-F_1(s)\bigr)\dd s\Bigr)=0 .
\end{equation}
In terms of the weights this means the following. For fixed \(S_0>2\),
Lemma~\ref{lem:sums}(b) with \(\Psi(\alpha)=F_1(1/\alpha-1)-1\) and the
substitution \(s=1/\alpha-1\) give, as \(D\to\infty\),
\[
 \sum_{\substack{b\in\Bs\\D^{1/S_0}<b\le D^{1/2}}}
 w_h(b)\Bigl(F_1\Bigl(\frac{\log(D/b)}{\log b}\Bigr)-1\Bigr)
 =\frac{\eu^{-\gamma}C_h}{\log D}
 \Bigl(\int_1^{S_0-1}\bigl(F_1(s)-1\bigr)\dd s+o(1)\Bigr).
\]
The integral on the right increases to \(2\) as \(S_0\to\infty\), and
\(2\) is also the limiting mass of the weights of the \(b>D^{1/2}\) on
this scale. So the two expressions have the values \(2\) and \(0\), and
the conjectured value \(C_h\) is the midpoint of the interval from
\(0\cdot C_h\) to \(2C_h\).

We claim no more than this. In particular we do not apply the upper bound
\eqref{eq:iwupper} to the numbers \(N_b(x)\), and we do not show that
such an application leads to the coefficient \(0\) of \eqref{eq:parity}. The hypothesis
\(\sH(1)\), under which the level \(D\) would satisfy
\(\log D\sim\log x\), is false by Remark~\ref{rem:FG}. A lower bound with
the coefficient \(0\) would be no better than the trivial bound
\(S_h(x)\ge0\). No lower bound for
\(S_h(x)\) is obtained in this way, and \eqref{eq:parity} is not a
statement about what other applications of the sieve can give.
\end{remark}

\section{Numerical data}\label{sec:numerics}
All statements of this section are numerical observations at the stated
checkpoints. They are not used in any proof.

\subsection{Practical shifted primes}
The practical numbers up to \(10^{10}\) were enumerated by a depth-first
search based on \eqref{eq:criterion} and stored as a bitmap, and the
primes were produced by a segmented sieve. The enumeration was compared
with a direct test of the definition by subset sums of divisors for
\(n\le10^6\), with a number-by-number application of the criterion up to
\(10^8\), and with factorisations in windows up to \(10^{10}\). Two
further programs served as checks. One recomputed the integer counts
\(B(x)\), \(\pi(x)\) and \(S_h(x)\) at \(x=10^8\), \(10^9\),
\(5\cdot10^9\) and \(10^{10}\) from the stored bitmap with its own prime
sieve. The other recomputed all quantities, including the sums
\(P_h(x)\), for \(x\le10^6\) from the list given by the direct test. The
sums \(P_h(x)\) for \(x>10^6\) were computed by one program only. Counts were recorded at \(28\) checkpoints from \(10\) to
\(10^{10}\), for the shifts \(h=\pm1,3,5,7,9,15\).

Table~\ref{tab:h1} compares \(S_1(x)\) with the prediction \(P_1(x)\) of
\eqref{eq:Ph}, and Table~\ref{tab:shifts} does the same for the seven
shifts at \(x=10^{10}\). In Table~\ref{tab:shifts} the last column is
\(A_h(x)\log x/x\), where \(A_h\) is the sum of the proof of
Theorem~\ref{thm:constant}. By that theorem it tends to \(C_h\). The
shifts \(3\) and \(9\) have the same weights \(\Sing_h\) and different
counts \(S_h\), and each count agrees with its own prediction.

\begin{table}[ht]
\centering
\begin{tabular}{rrrrcc}
\toprule
\(x\) & \(B(x)\) & \(S_1(x)\) & \(P_1(x)\) & \(S_1(x)/P_1(x)\)
 & \(S_1(x)(\log x)^2/x\)\\
\midrule
\(10^{6}\) & 97385 & 20947 & 21037.23 & 0.995711 & 3.998119\\
\(10^{7}\) & 829157 & 151721 & 151914.85 & 0.998724 & 3.941605\\
\(10^{8}\) & 7266286 & 1152583 & 1153117.39 & 0.999537 & 3.910962\\
\(10^{9}\) & 64782731 & 9076533 & 9079596.98 & 0.999663 & 3.897951\\
\(10^{10}\) & 582798892 & 73209376 & 73211826.60 & 0.999967 & 3.881487\\
\bottomrule
\end{tabular}
\caption{The count \(S_1(x)\) of primes \(p\le x\) with \(p-1\) practical
and the prediction \(P_1(x)\).}\label{tab:h1}
\end{table}

\begin{table}[ht]
\centering
\begin{tabular}{rrrccc}
\toprule
\(h\) & \(S_h(x)\) & \(P_h(x)\) & \(S_h(x)/P_h(x)\)
 & \(S_h(x)(\log x)^2/x\) & \(A_h(x)\log x/x\)\\
\midrule
\(1\) & 73209376 & 73211826.60 & 0.999967 & 3.881487 & 3.695624\\
\(-1\) & 73210475 & 73211826.64 & 0.999982 & 3.881545 & 3.695624\\
\(3\) & 32965999 & 32966603.31 & 0.999982 & 1.747824 & 1.663820\\
\(5\) & 56173826 & 56175241.74 & 0.999975 & 2.978279 & 2.835576\\
\(7\) & 60787773 & 60783292.53 & 1.000074 & 3.222906 & 3.068115\\
\(9\) & 32961696 & 32966601.76 & 0.999851 & 1.747596 & 1.663820\\
\(15\) & 21655193 & 21658306.80 & 0.999856 & 1.148136 & 1.093165\\
\bottomrule
\end{tabular}
\caption{Seven shifts at \(x=10^{10}\).}\label{tab:shifts}
\end{table}

Over the \(49\) pairs of a shift and a checkpoint \(x\ge10^8\), the
largest value of \(|S_h(x)/P_h(x)-1|\) is \(0.0026609\), at \(x=10^8\) and
\(h=15\). Over the \(70\) pairs with \(x\ge10^7\) it is \(0.0039092\), at
\(x=10^7\) and \(h=9\), and three of these pairs exceed \(3\cdot10^{-3}\),
namely \((x,h,S_h/P_h)=(10^7,9,0.9960908)\),
\((2\cdot10^7,3,1.0031008)\) and \((5\cdot10^7,15,0.9967726)\). These
statements concern the recorded checkpoints only. The prediction is not a
fit, since \(P_h\) uses only the factorisation of each practical \(n\), the
twin prime constant and \(\log(n+h)\).

Rough values of the constants are
\[
 C_1\approx3.70,\qquad C_3\approx1.65,\qquad C_5\approx2.83,\qquad
 C_7\approx3.06,\qquad C_{15}\approx1.09 .
\]
These are estimates of the series \eqref{eq:series} and not proved
digits. The values of \(r_d\) in \cite[Table 2]{WSW}, which stop at
\(d=20\), supply only part of it. For \(h=1\) the terms with \(d\le19\)
give \(3.46\), and the rest of the estimate is an allowance for the
remaining terms. For \(h\ne1\) the series also needs values \(r_{de}\)
with \(de>20\). The estimates agree to within \(0.015\) with the last
column of Table~\ref{tab:shifts}, which tends to \(C_h\) by
Theorem~\ref{thm:constant}. We attach an allowance of \(\pm0.03\) to
them, which has no proved coverage. At \(x=10^{10}\) the
quantity \(S_h(x)(\log x)^2/x\) exceeds these estimates by about
\(5\,\%\). The ratios are \(1.049\), \(1.059\), \(1.052\), \(1.053\) and
\(1.053\) for \(h=1,3,5,7,15\). This is an empirical observation.
Neither Conjecture~\ref{conj:asymptotic} nor
Theorem~\ref{thm:constant} prescribes a second-order term or its sign.
By partial summation, if
\(A_h(t)=Ct(1+a/\log t+o(1/\log t))/\log t\) for some constant \(a\), then
\(P_h(x)=Cx(1+(a+1)/\log x+o(1/\log x))/(\log x)^2\). Such an expansion of
\(A_h\) follows from the work of Cui. For each fixed \(m\), his formula
\cite[Theorem 1.2]{Cui} is an expansion of this form for \(B_m\), and by
\cite[(3.3) and (3.10)]{Cui} its error term is
\(O(y\log^5(2m)/(m(\log y)^2))\) uniformly in \(m\). Inserted in
\eqref{eq:Ah}, these expansions give one for \(A_h\) with \(C=C_h\), by
dominated convergence as in the proof of Theorem~\ref{thm:constant}. We
have not evaluated the resulting constant \(a\). For scale,
\(1/\log10^{10}=0.0434\). The unconditional
bound of Theorem~\ref{thm:upper}, about \(4C_1\approx14.8\) for \(h=1\), is
far above the observed value \(3.88\), as one expects of a sieve bound.

As a check of Lemma~\ref{lem:mass} and of Lemma~\ref{lem:sums}(b) we
computed the weights \(w_1(b)\) for all even practical \(b\le10^7\). The
partial sums \(\sum_{b\le y}w_1(b)\) are \(0.6476\), \(0.7420\),
\(0.7987\), \(0.8350\), \(0.8604\), \(0.8790\) at \(y=10^2,\ldots,10^7\),
and the scaled tails \(\eu^{\gamma}\log y\,(1-\sum_{b\le y}w_1(b))\) are
\(2.89\), \(3.17\), \(3.30\), \(3.38\), \(3.43\), \(3.47\). They rise
slowly towards the estimate of \(C_1\). This is consistent with the two
lemmas. It proves no rate of convergence and gives no digits of \(C_1\).

\subsection{The Liouville function on practical numbers}
The sums \(L_\B(x)\) were computed at the same \(28\) checkpoints.
Table~\ref{tab:liouville} lists them for \(x\ge10^5\), together with the
scaled values
\[
 y(x)=\frac{L_\B(x)}{x}\,(\log \eu x)^{-\Re\rho_1}
\]
and with the values of \(\Re[c_1\eu^{i\gamma_1w}]\),
\(w=\log\log(\eu x)\), for the fitted constant
\begin{equation}\label{eq:fit}
 c_1\approx0.9207+1.3907\,i,\qquad|c_1|\approx1.6679 .
\end{equation}
This constant is the least-squares fit of the shape of
Theorem~\ref{thm:liouville} to \(y(x)\) at the ten checkpoints
\(10^7\le x\le10^{10}\). The root mean square residual of the fit is
\(0.0167\), about \(1\,\%\) of the fitted amplitude, and the largest
observed value of \(|y(x)|\) is \(1.650\). If the fit is made over the
sixteen checkpoints \(10^5\le x\le10^{10}\) the residual is \(0.1334\), so
lower order terms are visible in that range.

\begin{table}[ht]
\centering
\begin{tabular}{rrrrr}
\toprule
\(x\) & \(B(x)\) & \(L_\B(x)\) & \(y(x)\) & fit\\
\midrule
\(10^{5}\) & 11751 & \(-715\) & \(-1.1096\) & \(-0.7639\)\\
\(2\cdot10^{5}\) & 22213 & \(-683\) & \(-0.5902\) & \(-0.2298\)\\
\(5\cdot10^{5}\) & 51441 & 379 & 0.1498 & 0.4636\\
\(10^{6}\) & 97385 & 2779 & 0.6042 & 0.9163\\
\(2\cdot10^{6}\) & 185111 & 8891 & 1.0589 & 1.2725\\
\(5\cdot10^{6}\) & 434171 & 27459 & 1.4670 & 1.5704\\
\(10^{7}\) & 829157 & 56157 & 1.6291 & 1.6619\\
\(2\cdot10^{7}\) & 1588962 & 105112 & 1.6504 & 1.6456\\
\(5\cdot10^{7}\) & 3770259 & 212937 & 1.4782 & 1.4812\\
\(10^{8}\) & 7266286 & 341938 & 1.2762 & 1.2701\\
\(2\cdot10^{8}\) & 14023187 & 501923 & 1.0046 & 1.0042\\
\(5\cdot10^{8}\) & 33503661 & 704841 & 0.6168 & 0.5989\\
\(10^{9}\) & 64782731 & 609311 & 0.2844 & 0.2728\\
\(2\cdot10^{9}\) & 125391086 & \(-201412\) & \(-0.0501\) & \(-0.0539\)\\
\(5\cdot10^{9}\) & 300625968 & \(-4415236\) & \(-0.4754\) & \(-0.4659\)\\
\(10^{10}\) & 582798892 & \(-13713432\) & \(-0.7828\) & \(-0.7499\)\\
\bottomrule
\end{tabular}
\caption{The sums \(L_\B(x)\), the scaled values \(y(x)\), and the fitted
main term \(\Re[c_1\eu^{i\gamma_1w}]\) with \(c_1\) as in
\eqref{eq:fit}.}\label{tab:liouville}
\end{table}

What the data show is limited. Between \(10^7\) and \(10^{10}\) the phase
\(\gamma_1w\) advances by \(2.12\), about one third of a period, and
between \(10^5\) and \(10^{10}\) by \(4.08\). On this stretch the data
follow the predicted shape, with the frequency \(\gamma_1\) and the
exponent \(\Re\rho_1\) taken from Proposition~\ref{prop:zeros} and only
the complex amplitude fitted. The fit does not prove that \(c_1\ne0\),
and it does not test the remainder term of
Theorem~\ref{thm:liouville}, because the margin \eqref{eq:margin} is too
small to separate \((\log x)^{\Re\rho_1}\) from \((\log x)^{-2}\) at these
\(x\).

We also compared \(\beta(x)\) with the right sides of \eqref{eq:beta2},
\eqref{eq:beta3} and \eqref{eq:beta4}, without their \(O\)-terms, at
\(22\) checkpoints \(10^3\le x\le10^{10}\). The differences, multiplied by
\(\log^2(\eu x)\), stay between \(-2.4\) and \(+1.5\) over the whole range
and between \(-0.7\) and \(+0.6\) for \(x\ge10^7\). At \(x=10^{10}\) they
are \(+0.38\), \(+0.23\) and \(-0.66\). So the three equations hold with
errors of the stated order and moderate constants. At these \(x\) the
error terms are of the same size as \(\beta(x)\) itself. The test
confirms the structure of the equations and not the dominance of the
main term.

\appendix
\section{The zeros of \texorpdfstring{\(F\)}{F}: proof of
Proposition~\ref{prop:zeros}}\label{sec:certificate}
The proof combines analytic bounds with a computation in interval
arithmetic. The computation is carried out by the ancillary program
\texttt{certify\_zeros.py}, and its output is the ancillary file
\texttt{certificate.log}. Throughout this appendix
\[
 k(u)=\frac{\rho(u)}{u+1}.
\]
Thus \(k\ge0\), \(\int_0^\infty k(u)\dd u=1\) by property (b) of
Section~\ref{sec:solution}, and
\[
 F(s)=1-\int_0^\infty k(u)\,(u+2)^{-s-1}\dd u,\qquad
 F'(s)=\int_0^\infty k(u)\log(u+2)\,(u+2)^{-s-1}\dd u .
\]

\subsection{Analytic bounds}
For \(\Re s\ge0\) we have
\(|1-F(s)|\le\int_0^\infty k(u)(u+2)^{-1}\dd u\le1/2\). For
\(\Re s\ge-5/2\) and \(s\ne0\) we have \(|1-F(s)|\le T_0/|s|\) by
\eqref{eq:T0}. One more integration by parts in the definition of \(V\)
gives
\[
 V=2^{5/2}+\tfrac52\,I,\qquad T_0=2\cdot2^{5/2}+\tfrac52\,I,\qquad
 I:=\int_0^\infty k(u)\,(u+2)^{3/2}\dd u .
\]
On \(j\le u\le j+1\) we have \(\rho(u)\le1/j!\) by
Lemma~\ref{lem:dickman} and
\((u+2)^{3/2}/(u+1)\le2\sqrt{u+2}\le u+3\le j+4\). So
\(I\le\sum_{j\ge0}(j+4)/j!=5\eu\) and \(T_0<49\). Hence \(\Re F(s)>0\) for
\(\Re s\ge0\), and also for \(\Re s\ge-5/2\) with \(|s|\ge50\). Every zero
of \(F\) in the half-plane \(\Re s\ge-5/2\) therefore lies in the rectangle
\[
 \mathcal R=\{s:\ -5/2\le\Re s\le0,\ |\Im s|\le50\},
\]
and not on its upper, lower or right edge. Moreover, since
\(\log^2(u+2)\le u+2\),
\begin{equation}\label{eq:F2}
 \sup_{\Re s\ge-5/2}|F''(s)|
 \le\int_0^\infty k(u)\,(u+2)^{3/2}\log^2(u+2)\dd u
 \le\sum_{j\ge0}\frac{(j+4)(j+3)}{j!}=21\eu<63 .
\end{equation}

\subsection{Enclosures of \texorpdfstring{\(F\)}{F} and
\texorpdfstring{\(F'\)}{F'}}
Let \(s\in\mathcal R\). The program encloses \(F(s)\) and \(F'(s)\) in
balls, in terms of three integers \(U\), \(D\) and \(q\), as follows.

\emph{Truncation.} The integrals are cut at \(u=U\). For
\(s\in\mathcal R\) the integrands of \(F\) and \(F'\) are at most
\(k(u)(u+2)^{3/2}\) and \(k(u)(u+2)^{3/2}\log(u+2)\) in modulus. As in the
bounds above, each discarded tail is at most
\(\sum_{j\ge U}(j+4)^2/j!\le2(U+4)^2/U!\), where the last inequality holds
for \(U\ge2\) because the ratio of successive terms is then below \(1/2\).

\emph{Taylor expansion of \(\rho\).} The interval \([0,U]\) is divided
into the \(4U\) cells \([a,a+1/4]\). On a cell write
\(R_a(t)=\rho(a+t/4)\) for \(0\le t\le1\). No cell contains an integer in
its interior. For \(a<1\) we have \(R_a=1\). For \(a\ge1\) the function
\(R_a\) solves
\[
 (a+t/4)\,R_a'(t)=-\tfrac14\,R_{a-1}(t),\qquad R_a(0)=\rho(a),
\]
and by induction on the cells it extends to an analytic function on the
disc \(|t|\le2\) with \(|R_a|\le2\) there. Indeed, integrating the
equation along a radius gives
\(|R_a(t)|\le\rho(a)+\tfrac12\sup|R_{a-1}|/(a-\tfrac12)\). This is at most
\(1+\tfrac12/\tfrac12=2\) for \(1\le a<2\), where \(R_{a-1}=1\), and at
most \(1+1/(a-\tfrac12)<2\) for \(a\ge2\). By Cauchy's estimate the Taylor
coefficients \(c_k\) of \(R_a\) at \(t=0\) satisfy \(|c_k|\le2^{1-k}\). So
on \(0\le t\le1\) the Taylor polynomial of degree \(D\) approximates
\(R_a\) with an error of at most \(2^{1-D}\). If \(d_k\) are the Taylor
coefficients of \(R_{a-1}\), the differential equation gives the
recursion
\[
 a(k+1)\,c_{k+1}=-\tfrac14\,(d_k+k\,c_k)\qquad(k\ge0).
\]
The program carries out this recursion in ball arithmetic, cell by cell.
It adds the error \(2^{1-D}\) at every evaluation of a Taylor polynomial,
including the evaluation at \(t=1\) which supplies the initial value of
the next cell.

\emph{Quadrature.} On each cell the integrals over \(0\le t\le1\) are
computed by the Gauss--Legendre rule with \(q\) nodes. As functions of
\(t\) the integrands of \(F\) and of \(F'\) are analytic in the disc
\(|t|\le2\), where \(u=a+t/4\) satisfies \(|u+1|\ge1/2\),
\(3/2\le|u+2|\le U+3\) and \(|\arg(u+2)|\le1/3\). For \(s\in\mathcal R\)
this gives \(|(u+2)^{-s-1}|\le(U+3)^{3/2}\eu^{50/3}\) and
\(|\log(u+2)|\le U+3\). So both integrands are bounded in modulus by
\[
 M_U:=4\,(U+3)^3\,\eu^{17}
\]
on the disc, and their Taylor polynomials of degree \(2q-1\) have an error
of at most \(2M_U2^{-2q}\) on \(0\le t\le1\). The rule integrates these
polynomials exactly, and its weights are positive with sum \(1\). So its
error on a cell is at most \(4M_U2^{-2q}\) in the variable \(t\), which is
\(M_U2^{-2q}\) in the variable \(u\), and the total quadrature error is at
most \(4UM_U2^{-2q}\).

The program adds the tail bound and the quadrature bound to the real and
to the imaginary part of each computed value. It refuses arguments \(s\)
outside \(\mathcal R\).

\subsection{The winding number}
For this step the program uses \((U,D,q)=(14,60,32)\) and a working
precision of \(100\) bits. The tail bound is less than
\(7.44\cdot10^{-9}\) and the quadrature bound is less than
\(1.45\cdot10^{-6}\). The program evaluates \(F\) at the points
\(-5/2+ij/8\) for \(0\le j\le400\), and it obtains the values at
\(-5/2-ij/8\) by conjugation. On each of the \(800\) segments between
consecutive points, linear interpolation of \(F\) has an error of at most
\(63\,(1/8)^2/8\), by \eqref{eq:F2}. So the image of a segment lies in the
rectangle spanned by the enclosures of the two values at its ends,
enlarged by this amount in both coordinates. The program tests that each
of the \(800\) enlarged rectangles has positive distance from \(0\), and
it prints a lower bound for the least of these distances. In our run this
lower bound is greater than \(0.35999\). So \(|F(s)|>0.35999\) for
\(\Re s=-5/2\) and \(|\Im s|\le50\), and \(F\) has no zero on the left
edge of \(\mathcal R\).

Each enlarged rectangle is convex and does not contain \(0\), so the image
of each segment can be deformed to its chord without crossing \(0\). The
images of the three other edges of \(\mathcal R\) lie in the half-plane
\(\Re F>0\). Together they can be deformed, within this half-plane, to
the path formed by the segment from \(F(-5/2-50i)\) to \(1\) and the
segment from \(1\) to \(F(-5/2+50i)\). Therefore the winding number about
\(0\) of the image of the boundary of \(\mathcal R\), traversed in the
positive sense, equals that of a closed polygon, each side of which lies
in a convex set not containing \(0\). This number is the sum of the
principal arguments of the ratios of consecutive vertices, divided by
\(2\pi\). The program encloses it in an interval and tests that this
interval lies strictly between \(2.5\) and \(3.5\). In our run the
interval is \(3.000\pm4.56\cdot10^{-4}\). So the winding number is \(3\),
and by the
argument principle \(F\) has exactly three zeros in \(\mathcal R\), counted
with multiplicity.

\subsection{The three zeros}
One zero is \(s=-1\), with \(F'(-1)=1\), by property (b) of
Section~\ref{sec:solution}. For \(\rho_1\) the program uses
\((U,D,q)=(48,200,111)\) and a working precision of \(240\) bits. The tail
bound is less than \(4.36\cdot10^{-58}\) and the quadrature bound is less
than \(3.66\cdot10^{-52}\). Six steps of Newton's iteration starting from
\(-2+6i\), each followed by rounding to the midpoint of the computed
ball, produce a point \(c^*\) with dyadic coordinates. Let
\(r=10^{-38}\). The program tests that the closed disc
\(|s-c^*|\le r\) lies in the region \(-2<\Re s<-1\), \(0<\Im s<50\), and
that
\begin{equation}\label{eq:rouche}
 |F(c^*)|+\tfrac{63}{2}\,r^2<r\,|F'(c^*)| ,
\end{equation}
with \(|F(c^*)|\) and \(|F'(c^*)|\) computed on balls from the enclosures
of \(F(c^*)\) and \(F'(c^*)\). It prints an upper bound for \(|F(c^*)|\)
and a lower bound for \(|F'(c^*)|\). In our run these bounds give
\(|F(c^*)|\le5.164\cdot10^{-52}\) and \(|F'(c^*)|\ge0.95621\).
By \eqref{eq:F2} we have
\(|F(s)-F(c^*)-F'(c^*)(s-c^*)|\le\tfrac{63}{2}r^2\) on the circle
\(|s-c^*|=r\). So \eqref{eq:rouche} and Rouch\'e's theorem, applied to
\(F\) and \(F'(c^*)(s-c^*)\), show that \(F\) has exactly one zero in the
disc and that this zero is simple. It is \(\rho_1\). The conjugate disc
contains \(\overline{\rho_1}\) and is disjoint from the first disc, and
\(-1\) lies in neither of them. Three zeros in three disjoint sets exhaust
the winding number. So these are all the zeros of \(F\) in \(\mathcal R\),
hence in the half-plane \(\Re s\ge-5/2\), and each of them is simple. This
proves Proposition~\ref{prop:zeros}.

\subsection{The ancillary files}
The file \texttt{certify\_zeros.py} is a program of \(152\) lines in
Python. It uses the ball arithmetic of the library Arb through the
package \texttt{python-flint}, version 0.9.0, with one thread. With this
package installed, the command
\begin{center}
 \texttt{python3 -B certify\_zeros.py}
\end{center}
runs it. The program tests the following conditions on balls, and it
stops with an error if one of them cannot be confirmed. Every point at
which \(F\) is evaluated lies in \(\mathcal R\). The enclosure of
\(F(-5/2+50i)\) lies in the half-plane \(\Re F>0\). Each of the \(800\)
enlarged rectangles has positive distance from \(0\). Each of the
arguments in the sum for the winding number is less than \(\pi\) in
modulus. The enclosure of the winding number lies strictly between
\(2.5\) and \(3.5\). The disc \(|s-c^*|\le r\) lies in the region
\(-2<\Re s<-1\), \(0<\Im s<50\). The inequality \eqref{eq:rouche} holds.
The count of the zeros in Proposition~\ref{prop:zeros} and their
simplicity use no other computed inequality. The program does not
test the stronger bounds quoted in the last three subsections. These are
the tail and quadrature bounds, the bound \(0.35999\) for the distances,
the width \(4.56\cdot10^{-4}\) of the winding interval and the bounds for
\(|F(c^*)|\) and \(|F'(c^*)|\). They are bounds computed on
balls and printed by the program, and we have read them from its output,
as we have read the enclosures listed below and the digits of \(\rho_1\)
in Proposition~\ref{prop:zeros}. On success its last line of output is
\begin{center}
 {\small\texttt{CERTIFIED: three zeros counting multiplicity, one in each
 of three disjoint sets.}}
\end{center}
The file \texttt{certificate.log} is the output of our run, which took a
few seconds and less than \(40\) MiB of memory. It contains the
bounds quoted above and the following enclosures. For the zero,
\begin{align*}
 \Re\rho_1&\in-1.9964675208400920023345463262852746068\pm2.05\cdot10^{-38},\\
 \Im\rho_1&\in\phantom{-}6.2597987984479554871238282052380259224\pm1.81\cdot10^{-38}.
\end{align*}
For the derivative and for the coefficient \(r(\rho_1)=-1/F'(\rho_1)\) of
Lemma~\ref{lem:H},
\begin{align*}
 \Re F'(\rho_1)&\in\phantom{-}0.89298323533594404955081223167922126\pm3.14\cdot10^{-36},\\
 \Im F'(\rho_1)&\in-0.34194874729989631285879296601034373\pm3.01\cdot10^{-36},\\
 \Re r(\rho_1)&\in-0.97663387579680759248767287174867727\pm4.26\cdot10^{-36},\\
 \Im r(\rho_1)&\in-0.37398096311822046917919279157720430\pm2.42\cdot10^{-36}.
\end{align*}
For the constants of \eqref{eq:T0}, computed from \(I=1-F(-5/2)\),
\begin{align*}
 V&\in17.46368964884646335294243164252453893928582866704946
 \pm3.08\cdot10^{-51},\\
 T_0&\in23.12054389833884354814918653936333125356451616855725
 \pm5.37\cdot10^{-51}.
\end{align*}
The program also checks that its enclosures of \(F(-1)\) and \(F'(-1)\)
contain \(0\) and \(1\). The proof of Proposition~\ref{prop:zeros} thus
depends on the correctness of Arb and of \texttt{python-flint}, and on the
correctness of the program as an implementation of the steps described in
this appendix.

\end{document}